\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage[a4paper,margin=23mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath,microtype}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Kaiwen Jin},pdftitle={Global exact controllability to trajectories for semilinear heat equations at critical logarithmic growth}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\allowdisplaybreaks[2]
\begin{document}
\title{Global exact controllability to trajectories for semilinear heat equations at critical logarithmic growth}
\author{Kaiwen Jin\thanks{\texttt{yui.ui.siki@gmail.com}}}
\date{December 28, 2026}
\maketitle

\begin{abstract}
We prove global exact controllability to bounded trajectories for the Dirichlet heat equation on a smooth bounded connected domain. The reaction is locally Lipschitz and satisfies
\( |f(s)|=O(|s|\log^2(2+|s|)) \) at infinity. The constant is arbitrary. In any space dimension, a bounded control on any nonempty open subset steers an arbitrary \(L^2\) initial state to the prescribed endpoint in any positive time. We first show how to add a smooth function just beyond a ball where we can act, to arbitrary accuracy in arbitrarily short time. Parabolic scaling makes the growth coefficient small on that ball. On an interval we compare heat determinants over two different time scales. In higher dimensions we move a rapidly oscillating solution across the boundary of the ball and solve the correction equation on both sides of the moving surface.
\end{abstract}

\section{Introduction}
Can a source acting in a small part of a domain steer a reaction--diffusion equation to a prescribed trajectory in arbitrarily short time? For a superlinear reaction the control may have to prevent blow-up long before it brings the solution to the desired state. We consider the Dirichlet problem
\begin{equation}\label{eq:heat}
\begin{cases}
 \partial_t y-\Delta y=f(y)+\mathbf1_\omega u &\text{in }Q=(0,T)\times\Omega,\\
 y=0 &\text{on }(0,T)\times\partial\Omega,\\
 y(0)=y_0 &\text{in }\Omega .
\end{cases}
\end{equation}
Here \(\Omega\) is a bounded connected smooth domain in \(\mathbb R^d\), \(d\ge1\), and \(\omega\) is any nonempty open subset of \(\Omega\). The states and controls are real, and \(u\) is essentially bounded. We impose no sign constraint and no bound on its size in advance.
We use the energy space
\[
 \mathcal W_T=\{y\in C([0,T];L^2(\Omega))\cap L^2(0,T;H^1_0(\Omega)):
          \partial_t y\in L^2(0,T;H^{-1}(\Omega))\}.
\]
The time derivative is distributional and \(H^{-1}\) is the dual of \(H^1_0\) with \(L^2\) pivot. The equation holds in this dual space almost everywhere in time, with tests in \(H^1_0(\Omega)\). We extend the control by zero in space and take endpoint values in \(L^2\).

\begin{theorem}\label{th:main}
Let \(d\ge1\), let \(\Omega\subset\mathbb R^d\) be a smooth bounded connected domain and let \(\omega\subseteq\Omega\) be nonempty and open. Let \(f:\mathbb R\to\mathbb R\) be locally Lipschitz and satisfy
\begin{equation}\label{eq:growth}
  \Lambda(f):=\limsup_{|s|\to\infty}\frac{|f(s)|}{|s|\log^2(2+|s|)}<\infty .
\end{equation}
Let \(T>0\), \(y_0\in L^2(\Omega)\), and let \(\bar y\in\mathcal W_T\cap L^\infty(Q)\) solve \eqref{eq:heat} with some initial value \(\bar y_0\in L^2(\Omega)\) and control \(\bar u\in L^\infty((0,T)\times\omega)\). There exist \(u\in L^\infty((0,T)\times\omega)\) and a solution \(y\in\mathcal W_T\) of \eqref{eq:heat} on the whole interval such that
\[
                            y(0)=y_0,\qquad y(T)=\bar y(T)\quad\text{in }L^2(\Omega).
\]
In particular, if \(f(0)=0\), any \(L^2\) initial state can be driven to zero in any positive time.
\end{theorem}

For a bounded reference in \(C([0,T];L^2)\cap L^2(0,T;H^1_0)\) with bounded control, the equation itself gives the time derivative required in \(\mathcal W_T\), since \(f(\bar y)\) is bounded.

The coefficient in \eqref{eq:growth} can be arbitrarily large. For example, the theorem applies to \(K s\log^2(2+|s|)\) for every real \(K\), and to the same function multiplied by \(\sin(e^{s^2})\). The control bound may depend on all the data. The solution from a general \(L^2\) datum need not be bounded down to time zero.

\subsection{The logarithmic threshold}

Fernández-Cara and Zuazua \cite[(1.6)]{FCZ} formulated the problem of reaching at time \(T\) the endpoint of any bounded solution of the same system. This formulation includes control to zero when \(f(0)=0\). In \cite[Theorems 1.1 and 1.2]{FCZ} they proved controllability for \(f(s)=o(|s|\log^{3/2}|s|)\), under their local solvability hypothesis (1.3), and exhibited examples with growth \(|s|\log^p|s|\), \(p>2\), for which controllability fails. We write the reaction on the right of \eqref{eq:heat}, reversing the sign convention in \cite{FCZ,LB20,LB26}.

The difference between the two exponents matters even for simple nonlinearities. Consider bounded initial data and \(1<p<2\). For \(f(s)=\pm|s|\log^p(1+|s|)\), the results of Le Balc'h \cite[Theorems 2.2 and 2.5, Section 7]{LB20} give control to a nonpositive state for the plus sign and a nonnegative state for the minus sign in any positive time, and control to zero in sufficiently large time for both signs. For \(f(s)=Ks\log^p(2+|s|)\) with any real \(K\), Le Balc'h \cite[Theorem 1.1]{LB26} proved global control to zero in \emph{every} positive time. The extension in \cite[Section 6.2]{LB26} allows a differentiable profile in the logarithmic variable with a derivative bound, up to a lower order term.

The earlier version of this work \cite[Theorem 1]{LT} assumed \(\Lambda(f)=0\). This article supersedes that version. We retain the observation theorem on an interval \cite[Theorem 3]{LT} and the use of a moving oscillation in higher dimensions. We give their proofs here and explain how to obtain arbitrary accuracy when the normalized reaction stays of fixed size.

\subsection{From a small ball to the prescribed trajectory}

Consider a ball of radius \(l\) inside the control region. Suppose that, from any continuous state vanishing at the boundary, we can add a smooth function supported in a slightly larger ball, up to any prescribed uniform error and in arbitrarily short time. A finite sequence of such additions can move the region of action along a path. The key is to prove this property on the unit ball under a bound \(\Lambda(f)<\kappa_d\) that depends only on dimension. Indeed, in the rescaled equation the reaction is \(l^2 f\), and
\[
                         \Lambda(l^2 f)=l^2\Lambda(f).
\]
We can therefore fix the radius along the path before choosing the time and error of any addition. Sections~\ref{sec:steer} and~\ref{sec:add} show how to start from \(L^2\), propagate the additions and make the last correction exactly by linear control near the reference.

\paragraph{One space dimension.}
For a state bounded by \(R\), a secant of the reaction against a bounded reference can be as large as a constant times \(\log^2 R\). Even an observation cost of order \(\exp(C\sqrt M)\) for a potential of size \(M\) can then exceed \(R\). We need to control the constant in this exponent.

Observation from measurable sets is known for a fixed potential bound \cite{WZ,Zhu}. In the time-independent case Zhu and Zhuge \cite[Corollary 1.6]{ZZ} obtain an \(L^2\) observation inequality on an interval with a square-root term in the exponent. Their time-dependent estimate \cite[Theorem 1.1]{ZZ} involves derivatives of the potential. Our secant may depend measurably on both space and time, and we use \(L^1\) observation on an open subinterval to obtain bounded controls.

In Section~\ref{sec:interval} we compare determinants for evolution from initial data with determinants for heat entering later from an endpoint. We first derive the global observation estimate. For the local addition we restart the evolution on a smaller interval for a much shorter time. This makes the effect of the new boundary exponentially small. The earlier evolution has already suppressed the large singular indices. Comparing the two time scales gives enough room to bound both the control and the error in the uniform norm. All controls here act in the interior. For the one-dimensional cubic source, Lü and Wang \cite[Theorem 1.2]{LW} obtained exact control to trajectories with a boundary control.

\paragraph{Two or more space dimensions.}
The principal oscillation in Sections~\ref{sec:tube} and~\ref{sec:principal} grows exponentially towards the inside of a moving tube. Deforming its level sets keeps the argument of \(f\) fixed where the amplitude is large. At the growth rate \eqref{eq:growth}, increasing the frequency need no longer make the scaled reaction tend to zero. We use smallness only to solve an equation in the interior. In Sections~\ref{sec:inverse} and~\ref{sec:nonlinear} we construct a right inverse using two exponential weights, so that the correction solves the homogeneous linear equation on the exterior side exactly. Section~\ref{sec:glue} then gives an arbitrarily small terminal error by comparison in the exterior.

\section{Reaching a bounded trajectory}\label{sec:steer}

Write \(P=\partial_t-\Delta\), \(S_D(t)=e^{t\Delta_D}\) for the Dirichlet semigroup, and \(\mathcal C=C_0(\Omega)\) for continuous functions on \(\overline\Omega\) vanishing on the boundary, with the uniform norm. We recall a few analytic facts in Appendix~\ref{app:analysis}.

\subsection{A bounded starting state}\label{ss:smooth}

The initial step requires some care because the growth assumption gives no control of the Lipschitz constants of \(f\) on large intervals. We shall obtain a solution with zero control up to some \(0<t_*<T/4\), with \(f(y)\in L^2\) and \(y(t_*)\in\mathcal C\).

Choose \(0<\gamma<\min(1,2/d)\). There is \(C\ge1\) with
\(|f(r)|\le C(1+|r|^{1+\gamma})\). Define \(H(t)=S_D(t)|y_0|+1\), so \(1\le H(t)\le C_0t^{-d/4}\) for \(0<t\le1\) by the Gaussian bound. For a sufficiently large \(C_1\), set
\[
 a(t)=1+C_1\int_0^t(1+r^{-d\gamma/4})\,dr.
\]
Use \(a\le2\) on a sufficiently short interval \([0,t_*]\) with \(t_*<T/4\). Then
\((\partial_t-\Delta)(aH)=a'H\ge C(1+(aH)^{1+\gamma})\).
For \(f_n(r)=f(\max(-n,\min(r,n)))\) and similarly clipped data, the global Lipschitz equations with zero control have solutions by contraction on short intervals and iteration. Comparison with \(\pm aH\) gives \(|y_n|\le aH\). Indeed their boundary inequalities and initial inequalities hold, and testing the positive part of each violation and applying Gronwall uses only the finite Lipschitz constant for that \(n\). The barriers lie in \(C_tL^2_x\cap L^2_tH^1_x\) with nonzero boundary values, while the positive parts of the violations lie in \(L^2_tH^1_0\). The time derivatives of the differences before taking positive parts are square integrable with values in \(H^{-1}\), since \(d\gamma/4<1/2\).

The sources are dominated by \(C'(1+t^{-d\gamma/4})H\) in \(L^2((0,t_*)\times\Omega)\) since \(\|H(t)\|_2\) is bounded. Uniform energy bounds give an a.e. convergent subsequence because the Dirichlet spectral tails are uniformly small in spacetime \(L^2\) by the integrated gradient bound, and each fixed coefficient is bounded in \(H^1\) in time. Dominated convergence now gives strong \(L^2\) convergence of the sources to \(f(y)\), and the energy estimate gives convergence in \(C_t L^2\cap L^2_tH^1_0\) and convergence of the derivatives in \(L^2_tH^{-1}\). No uniqueness for unbounded states is required.

The solution is bounded on the last half of this interval. Whenever the source is bounded on a closed subinterval, the variation-of-constants formula gives continuity in \(\mathcal C\) at every time strictly after its left endpoint. Indeed truncate the Duhamel integral at distance \(\delta>0\) from the evaluation time. The resulting terms are continuous with values in \(\mathcal C\) by positive-time heat smoothing and strong continuity. The discarded part is uniformly bounded by \(\delta\) times the source bound. In particular the reference belongs to \(C([t_*,T];\mathcal C)\) with its given essential bound. Put \(g=y(t_*)\) and \(b=\bar y\).

\subsection{Secants and bounded controls}\label{ss:cost}

We give a fixed point argument for two uses. For the last step we will impose zero terminal error. In the one-dimensional construction we will need a small uniform error, with a bound on the control independent of the potential.

Let \(b\) be any bounded controlled solution on an interval of length \(S\), writing its starting time as zero. Write \(B\ge\|b\|_\infty\), \(g_b(t,X,r)=f(b(t,X)+r)-f(b(t,X))\) and
\[
 M_R=1+\sup_{|b'|\le B,\ 0<|r|\le R}
              |f(b'+r)-f(b')|/|r|.
\]
The supremum is finite and
\begin{equation}\label{eq:secant}
 \limsup_{R\to\infty} M_R/\log^2 R\le\Lambda(f).
\end{equation}
Indeed as \(|r|\to\infty\), the ratios \(|b'+r|/|r|\) and
\(\log(2+|b'+r|)/\log |r|\) tend uniformly to one. On each remaining compact range use a Lipschitz constant. The threshold in \(R\) can depend on \(B\).

\begin{lemma}\label{lem:cap}
Let \(O\Subset\Omega\) be a nonempty open set, \(z_0\in L^\infty(\Omega)\), \(R,S>0\), \(H,\epsilon\ge0\). Suppose for every measurable real \(|a|\le M_R\) there exists a control with \(\|v\|_\infty\le H\) such that the zero Dirichlet solution of
\[
 Pz=a z+\mathbf1_O v,\qquad z(0)=z_0,
 \qquad\text{satisfies}\qquad \|z(S)\|_\infty\le\epsilon .
\]
If
\begin{equation}\label{eq:H1}
 K:=e^{M_R S}\big(\|z_0\|_\infty+S H\big)<R,
\end{equation}
the same conclusion holds with \(az\) replaced by \(g_b(t,X,z)\), with \(\|z\|_\infty\le K\).
\end{lemma}
\begin{proof}
By comparison the linear solution for any control with the stated cap is bounded by \(K\). We use a fixed point to replace \(az\) by \(g_b(z)\). To account for a possibly discontinuous quotient at zero, let \(c_R\) be clipping to \([-R,R]\) and set
\[
 a_\delta(q)=g_b(c_R(q))c_R(q)/(c_R(q)^2+\delta^2),\qquad \delta>0 .
\]
For spacetime \(q\in L^2\) this coefficient is bounded by \(M_R\), and the map is continuous into \(L^2\) by the a.e. subsequence criterion and bounded convergence. Let \(\mathcal Z(q)\) consist of all linear solutions with \(a=a_\delta(q)\), the prescribed initial value, terminal norm at most \(\epsilon\) in \(L^\infty\) and control norm at most \(H\). These sets are nonempty and convex. Their union is relatively compact in \(L^2\) by the energy bounds and the compactness argument in Appendix~\ref{app:analysis}. Its closed convex hull \(D\) is compact, since a finite net for the union gives a compact polytope approximating all convex combinations to the same tolerance.

The graph on \(D\) is closed. Indeed take strongly convergent inputs and outputs. The controls have a weakly convergent subsequence in \(L^2\) respecting the cap by closed convexity. The coefficient products converge strongly in \(L^2\) by the two strong convergences and uniform bounds. Each time coefficient of the states against a fixed eigenfunction is bounded in \(H^1\) in time and converges uniformly along a subsequence, giving weak convergence of both traces in \(L^2\) by the uniform energy bound and density. The terminal cap passes to this limit by testing against signed indicators. Passage in each scalar equation gives the graph closure.

Take finite open \(1/n\)-nets \(q_i\) in \(D\), select \(z_i\in\mathcal Z(q_i)\), and average the \(z_i\) using weights proportional to \((1/n-\|q-q_i\|_2)_+\). This continuous map of \(D\) into the hull of the \(z_i\) has a fixed point there by Brouwer's fixed point theorem. A subsequence of these points tends to some \(q\in D\). All participating \(z_i\) have distances tending uniformly to zero from \(\mathcal Z(q)\), since otherwise compactness gives a contrary limit pair in the closed graph. The set \(\mathcal Z(q)\) is closed and convex, so \(q\in\mathcal Z(q)\).

At that fixed point \eqref{eq:H1} removes clipping, and the defect in replacing \(a_\delta(q)q\) by \(g_b(q)\) is at most \(M_R\delta/2\). Let \(\delta\downarrow0\). The same compactness, trace and control arguments and local Lipschitz continuity give the exact nonlinear solution.
\end{proof}

Now take \(O\) a ball compactly contained in \(\omega\), \(R=1\), \(S=(T-t_*)/2\) and \(b\) a translate of the actual reference along any such interval in \([t_*,T]\). Take \(B=\|\bar y\|_\infty\). By Fern\'andez-Cara and Zuazua \cite[Theorem 3.1]{FCZ}, with potential \(-a\) on the left, we may take \(\epsilon=0\) and \(H=C(\Omega,O,S,M_1)\|z_0\|_2\). Thus there is \(\nu>0\), independent of the starting time, such that \(\|z_0\|_\infty<\nu\) implies \eqref{eq:H1}. Adding \(b\) and its control to the resulting difference and control gives exact agreement after time \(S\).

\section{Propagation of local additions}\label{sec:add}

In the next proposition the force replaces \(\mathbf1_\omega u\) in \eqref{eq:heat}. The two constants are independent of the starting state, time and accuracy.

\begin{proposition}\label{prop:add}
For every \(d\ge1\) there are \(\kappa_d>0\) and \(0<c_d<1/4\) with the following property. Suppose \(\overline{B(0,3)}\subset\Omega\) and \(\Lambda(f)<\kappa_d\). Given \(G\in\mathcal C\), \(F\in C_c^\infty(B(0,1+c_d))\) and \(\delta,\varepsilon>0\), there are \(0<\tau<\delta\), a bounded force supported in a compact subset of \(B(0,1)\) in space, and a bounded energy solution \(y\in C([0,\tau];\mathcal C)\) from \(G\) with
\[
                   \|y(\tau)-G-F\|_\infty<\varepsilon .
\]
\end{proposition}

We first deduce the theorem. The propagation uses the idea of successive additions from \cite[Section 2]{Jin}. We include the argument for bounded measurable forces.
\subsection{Propagation along a path}

Call an open set \(U\subset\Omega\) available if for every \(G\in\mathcal C\), \(F\in C_c^\infty(U)\), and every positive time and error allowance, one can reach within that uniform error of \(G+F\) from \(G\) in strictly less than that time by a bounded force in the original actuator and a bounded energy trajectory continuous in \(\mathcal C\). Open subsets inherit this property. Any union has it by covering the compact support, taking a smooth partition of unity there and making finitely many successive additions with summable errors and times. Start each addition from the previous actual output. The initial actuator is available by using \(F/h\) for duration \(h\). The mild equation on a ball of radius \(2+\|G\|_\infty+\|F\|_\infty\) maps that ball into itself and contracts for small \(h\). At the end the free terms tend uniformly to \(G+F\) by strong continuity and the reaction term is \(O(h)\).

An available \(U\) allows us to reproduce to arbitrary terminal accuracy and with arbitrarily small additional time a given bounded trajectory from \(G\in\mathcal C\) of duration \(L\), whose bounded forcing is supported in a compact subset of \(U\) in space. First approximate the force in \(L^p((0,L)\times\Omega)\), \(p>d+2\), by step functions of time with smooth spatial values compactly supported in \(U\). One may approximate in spacetime by smooth functions and then by time sampling. The forward Dirichlet heat convolution maps this norm to the uniform norm by Gaussian domination and Hölder's inequality since \(p>(d+2)/2\). Clip the reaction on a ball exceeding the trajectory bound by two. Gronwall for the mild equation gives uniform convergence of the new trajectories, so clipping is inactive.

For a fixed such step approximation subdivide its constant pieces into steps of length at most \(h\). On a step of length \(\ell\) with spatial force \(W\), use the unforced nonlinear evolution followed by the addition of \(\ell W\). Starting at the exact state the error is at most
\[
 \ell \sup_{0\le r\le h}\|S_D(r)W-W\|_\infty+C\ell^2.
\]
Indeed the two solutions on the step differ by \(O(\ell)\) before the addition, so the reaction terms in the integrals differ by \(O(\ell^2)\). The free flow with clipping is \(e^{C\ell}\)-Lipschitz. Hence the sum of the step errors multiplied by \(e^{CL}\) tends to zero, and free segments remain below the clipping threshold. With this finite subdivision fixed, replace each formal addition by an available one from the actual current state, choosing their total error much smaller than \(e^{-CL}\) times the desired tolerance and their total duration below the allowance. The same propagation estimate holds on the free segments. On the additions themselves use the actual untruncated trajectories, individually bounded with no common bound needed in advance. The dynamics is autonomous. This proves the reproduction assertion.

For an available ball \(B(c,l)\) take \(\overline{B(c,3l)}\subset\Omega\) and
\[
                  l^2 \Lambda(f)<\kappa_d .
\]
Under \(X=c+lX'\), \(t=l^2t'\) the domain contains the required closed ball, the normalized reaction is \(l^2 f\), and its limsup is exactly \(l^2\Lambda(f)\). Apply Proposition~\ref{prop:add} with the rescaled datum and increment, the original error tolerance and a time allowance divided by \(l^2\). The physical force is the normalized force divided by \(l^2\), supported compactly in the smaller ball. The energy spaces and continuous trajectories transfer by this fixed change of variables. Reproduction with half of each allowance reserved shows that \(B(c,(1+c_d)l)\) is available.

Starting inside \(\omega\), connect to any interior point by a compact polygonal path in \(\Omega\), possible because the set reachable by polygonal paths and its complement are relatively open. Choose \(l\) small enough for the preceding conditions along the whole path and for the initial ball to lie in \(\omega\). Steps shorter than \(c_d l/2\) put each new ball inside the preceding enlargement. There are finitely many steps for each point. Taking the union shows that \(\Omega\) is available.

\begin{proof}[Proof of Theorem~\ref{th:main} given Proposition~\ref{prop:add}]
Recall \(g=y(t_*)\), \(b=\bar y\), and the uniform threshold \(\nu\) after Lemma~\ref{lem:cap}.

Approximate \(b(t_*)-g\) by \(F\in C_c^\infty(\Omega)\) within \(\nu/4\) in the uniform norm, by cutoff and mollification. Make the addition with error \(<\nu/4\) in time \(h<(T-t_*)/2\) so small that \(\|b(t_*+h)-b(t_*)\|_\infty<\nu/4\). At this actual time the state is within \(\nu\) of the reference. Apply Lemma~\ref{lem:cap} for the fixed duration and then use the reference itself. The finitely many controls are bounded, and the concatenated weak equation has no jump terms by equality of the \(L^2\) traces. Its source is square integrable by the initial smoothing estimate and subsequent boundedness. The solution has exactly the energy, derivative and endpoint properties of the theorem, with no condition on \(f(0)\). Zero is an admissible reference with zero control when \(f(0)=0\).
\end{proof}

\section{Observation on an interval}\label{sec:interval}

We need to produce a small terminal error for a difference supported initially just beyond the actuator. We first prove a global observation estimate of independent interest. Its proof also gives the interpolation argument for the local estimate, where the price must be small compared with the gain in the error term.

\begin{theorem}\label{th:obs}
Let \(J\Subset(0,1)\) be a nonempty open interval. There is a constant \(C_J\) such that for every \(S>0\), \(M\ge0\) and real \(V\) measurable on \((0,S)\times(0,1)\) with \(|V|\le M\), each homogeneous Dirichlet solution of \(u_t-u_{xx}=Vu\) with \(u(0)\in L^2\) satisfies
\begin{equation}\label{eq:I1}
\|u(S)\|_2\le \exp[C_J(1+S^{-1}+\sqrt M)]
       \int_0^S\int_J|u|.
\end{equation}
\end{theorem}

In this section \(u\) denotes the observed solution. We prove \eqref{eq:I1} first for smooth real potentials. The determinant argument for transported sine modes in Zhu \cite[Lemma 3.1]{Zhu} suggests working in the chamber of ordered points. We need a sampling estimate that remains effective when \(M\) is as large as the square of the number of sampling points.

We use the leading left singular functions of the evolution. Their evaluation determinants have a fixed sign. To bound ratios of these determinants, we compare them with determinants made from pulses entering at an endpoint after the evolution has started. The pulses can then be chosen to travel to the observation interval in disjoint moving boxes. These auxiliary boundary data enter only the proof of the inequality.

\subsection{The ordered chamber and the singular functions}

Fix \(0\le t_0<t\le S\), let \(U=U(t,t_0)\) be the evolution operator from \(t_0\) to \(t\) on \(L^2(0,1)\), put \(\Delta=t-t_0\), and denote by \(K(x,z)\) its continuous interior kernel. For example, iteration against the free kernel bounds the absolute value of the \(j\)-th Duhamel kernel by the free kernel times \((M\Delta)^j/j!\), by the semigroup law. Continuity at positive time follows by first restricting each time simplex away from its faces, with the complementary bound proportional to their discarded volume. On \(C_k=\{0<x_1<\cdots<x_k<1\}\) the kernel of the exterior power of \(U\) is
\[
                 \det[K(x_i,z_j)]_{i,j=1}^k .
\]

Indeed one extends data antisymmetrically to the cube and sorts the variables of integration. The unitary identification with the antisymmetric subspace uses the factor \(1/\sqrt{k!}\) on extension and its reciprocal on restriction. The product evolution on the cube solves the heat equation with potential \(\sum_i V(t',x_i)\) at intermediate time \(t'\), with zero values on the walls, and antisymmetry gives zero values on collision faces. By uniqueness this determinant is the Dirichlet evolution kernel in the chamber.

The free chamber kernel is positive in the interior. Indeed it is nonnegative by comparison, and for each interior source point it is nonzero at positive time since the first sine determinant does not vanish there. The latter follows from the Vandermonde formula, since \(\sin(j\pi x)/\sin(\pi x)\) is a polynomial of degree \(j-1\) in \(\cos(\pi x)\). The strong maximum principle now gives strict positivity. Thus the kernel with potential is strictly positive at interior pairs by comparison with the free chamber heat kernel multiplied by \(e^{-kM\Delta}\). Equivalently, comparison first on smooth nonnegative initial tests gives the kernel inequality by continuity.

The first free chamber eigenvalue is \(\pi^2\sum_{i=1}^k i^2\), by antisymmetrizing the tensor sine basis. For the singular values of \(U\) in decreasing order the chamber energy bound gives
\begin{equation}\label{eq:I2}
\prod_{i=1}^k\sigma_i=\|\wedge^k U\|
 \le e^{(kM-\pi^2\sum_{i=1}^k i^2)\Delta},\qquad
 \sigma_k\le e^{(M-\pi^2 k^2/3)\Delta}.
\end{equation}
The product identity follows from the orthonormal singular bases of the compact operator \(U\). Strict positivity in every order ensures rank at least \(k\) for every \(k\).

For each \(k\), the largest eigenvalue of \((\wedge^k U)^*(\wedge^k U)\) is simple and its eigenvector can be taken strictly positive almost everywhere. Indeed the kernel is strictly positive, so taking an absolute value strictly increases the quadratic form of a sign-changing real function. A nonzero nonnegative eigenfunction for the top eigenvalue is positive by the equation, and two such eigenfunctions cannot be orthogonal. This proves \(\sigma_k>\sigma_{k+1}\), since equality would give two independent maximizing wedges. With real right and left singular functions \(r_j,l_j\), orient the first \(k\) pairs so \(\det[r_j(z_i)]>0\) almost everywhere in \(C_k\). Setting \(E_k=\mathrm{span}(l_1,\ldots,l_k)\), its evaluation determinant satisfies
\begin{equation}\label{eq:I3}
D_E(X)=\det[l_j(x_i)]=
  \frac{\int_{C_k}\det[K(x_i,z_j)]\,\det[r_j(z_i)]\,dZ}
       {\sigma_1\cdots\sigma_k}>0 .
\end{equation}
We take the continuous representatives \(l_j=Ur_j/\sigma_j\). In particular the spaces \(E_k\) are nested.

\subsection{Comparison with later boundary inputs}\label{ss:comparison}

Take finitely many nonnegative smooth nonzero traces supported in successive disjoint open time windows strictly between \(t_0\) and \(t\). For each let \(B_j\) denote the final profile of the same equation with that trace on the right endpoint, zero data on the left and zero initial data. Order the initial kernel columns by position, then all boundary columns by increasing time. Every sorted square determinant on ordered interior rows is positive at \(t\).

To see this, use induction on the number of boundary columns. Up to the last selected injection the determinant is zero if its last column has not started. During and after that injection it solves the chamber equation by multilinearity in the rows. It vanishes on collisions and on the left wall. Its right wall value is the last trace times the preceding minor since all other traces have stopped. This is nonnegative and positive somewhere by induction. Comparison and the strong maximum principle give the assertion. The argument applies to each sublist, and also gives nonnegativity at intermediate times during the last injection. The empty determinant is one.

Write \(D(R,A)\) for a minor with row and column sets \(R,A\) in sorted order. If \(|R|=|A|=k-1,\ a<c,\ b<d\), with new indices distinct from the respective old ones, then
\[
 D(Ra,Ab)D(Rc,Ad)-D(Ra,Ad)D(Rc,Ab)=D(R,A)D(Rac,Abd)\ge0 .
\]
This is the complementary two-row, two-column determinant identity in the sorted matrix. Equivalently, move both new rows and both new columns to the end in their own order and take a Schur complement. The insertion signs on the left have the same product as the two permutations on the right. Thus the ratio of the minor with row \(c\) to the minor with row \(a\) can only increase if one column is replaced by a later column.

Let \(I\) be an open interval compactly contained in the output interval and \(X\) an ordered \(k\)-tuple in \(I\). Write \(X_i(x)\) for the sorted tuple obtained by replacing \(x_i\) by \(x>\sup I\). Starting with any initial tuple \(Z\), replace the initial columns from right to left by a selected list of \(k\) boundary columns, latest first. The last identity bounds the ratio of the two kernel minors by \(D_B(X_i(x))/D_B(X)\), where \(D_B\) uses this list. Multiply across and integrate with the positive weight in \eqref{eq:I3}. Cramer's rule for the evaluation rows, taking absolute values to allow for reordering, gives for each \(v\in E_k\)
\begin{equation}\label{eq:I4}
|v(x)| D_B(X)\le\sum_i |v(x_i)|D_B(X_i(x)).
\end{equation}
In particular no lower bound on a small singular value enters this comparison.

We will also use \eqref{eq:I3}--\eqref{eq:I4} for an operator which first evolves on a larger bounded interval, restricts to a smaller one and finishes evolving there. In \eqref{eq:I3} use the input chamber for the integral, the output chamber for \(X\). Indeed the composite minors are integrals of products of evolution minors over the smaller intermediate chamber, by expansion and sorting. They are positive, so the singular space argument is unchanged. Take boundary inputs on the smaller interval strictly after this restriction. The pure initial minors are then positive at every positive elapsed time after restriction. The mixed induction starts only when the last selected input begins, avoiding any compatibility condition at the restart. On any other interval, the free sine argument uses the affine rescaling of its spatial coordinate.

\subsection{An integrated determinant lower bound}

A direct lower bound on a single interpolation minor would cost too much. We will bound a determinant of order \(2N\) from below and then choose a rank between \(N\) and \(2N\).

Assume \(N\ge N_I\) is an integer, \(M\le N^2,\ \Delta\ge 3/N\). We exhibit \(2N\) pulses, all of size at most one in the last \(2/N\) units of time, such that
\begin{equation}\label{eq:I5}
\int_{C_{2N}\cap I^{2N}} D_B(X)\,dX\ge e^{-C_I N^2}.
\end{equation}
Choose \(2N\) increasing equispaced points \(p_i\) in a fixed closed subinterval of \(I\), separated by \(b/N\) for some fixed \(b>0\). Write \(h=\eta/N\), with \(0<\eta<b/8\), and put
\[
 t_i=t-(1-h/2-p_i)/N,\qquad s_i=t_i-\beta/N^2,\qquad 0<\beta<b/8 .
\]
The traces are \(\psi(N^2(t'-s_i))\) for a common nonzero \(0\le\psi\le1\) smooth and compactly supported in \((0,\beta)\). Their windows are disjoint, with \(t-t_i\) between \(c_I/N\) and \(1/N\) and \(s_1>t_0\). From \(s_i\) to \(t_i\) keep an interval of length \(h\) fixed at \((1-h,1)\). From \(t_i\) to \(t\) translate it left at speed \(N\). Its final center is \(p_i\). Intervals in use are strictly ordered and disjoint since the preceding interval has moved at least \((b-\beta)/N\) by the next start, and thereafter the separation cannot decrease.

In each such interval let \(w_i\) solve the heat equation with constant potential \(-M\), zero data at \(s_i\), the stated right trace during the stationary part, and all other boundary values zero. For the first \(j\) columns, at every time from \(s_j\) onward their chamber determinant dominates \(\prod_{i=1}^j w_i\) on the product of these intervals. Indeed the product is a subsolution for the chamber potential. Its initial value at \(s_j\) is zero, and it vanishes on every product face except during the last injection on the face \(x_j=1\), where the claim follows from the preceding determinant bound by induction. The determinant is nonnegative everywhere else on the boundary by Section~\ref{ss:comparison}. Comparison on each product box (each coordinate may translate independently) proves the claim, including through the change of velocity by continuity.

At \(t_i\) the function \(w_i\) is bounded below by a fixed positive number on the middle third, by scaling space by \(N\), time by \(N^2\), comparison with potential \(-1\) in these variables, and strict positivity for the fixed trace. In moving coordinates \(z\in(0,h)\) its equation is
\(w_{t'}=w_{zz}-Nw_z-Mw\).
Writing \(w=e^{Nz/2-(M+N^2/4)(t'-t_i)}W\) gives the free Dirichlet heat equation for \(W\). The spatial exponential has uniformly bounded ratio. For \(\ell=(t-t_i)/h^2\ge cN\), the sine series for the free kernel on the rescaled unit interval is bounded below on the middle third squared by \(c e^{-\pi^2\ell}\), since the sum of terms with frequency at least two is bounded by \(2\sum_{n\ge2}e^{-n^2\pi^2\ell}\). As also \(\ell\le C N\), the final \(w_i\) is at least \(c e^{-CN}\) on the middle third. Integrating over the product of the final middle thirds yields \((c h e^{-CN})^{2N}\), which implies \eqref{eq:I5}.

\subsection{Sampling on the singular spaces}

For \(0\le k\le 2N\) let \(d_k\) be the maximum, among the \(k\)-subsets of these pulses, of the integral of their sorted minor on \(C_k\cap I^k\), with \(d_0=1\). Each profile has norm at most \(e^{2M/N}\le e^{2N}\) by comparison. Thus \(d_{N-1}\le e^{C N^2}\) by determinant expansion. Since \(d_{2N}\ge e^{-C N^2}\), telescoping logarithms gives some \(N\le k\le2N\) with \(d_{k-1}/d_k\le e^{CN}\).

Use its maximizing subset in \eqref{eq:I4}. Integrate, expanding the right side along row \(x\). Integration in \(x_i\) costs at most \(\|v\|_{L^1(I)}\) and every remaining integral is at most \(d_{k-1}\). Hence for \(v\in E_N\subset E_k\)
\[
 |v(x)|\le k^2 e^{2N} d_{k-1}d_k^{-1}\|v\|_{L^1(I)}
       \le e^{CN}\|v\|_{L^1(I)} \qquad (x>\sup I).
\]
Use two separated intervals in \(J\), applying this estimate from the left interval to points to its right and its reflection from the right interval to points to its left. Reflection conjugates the evolution by a unitary, so it reflects \(E_N\) as well. Their choices of \(k\) need not agree. This gives \(\|v\|_2\le e^{CN}\|v\|_{L^1(J)}\).

Project \(u(t)\) onto \(E_N\), and bound the complementary projection in \(L^2\) by \eqref{eq:I2} applied to \(u(t_0)\). We obtain with \(c>0\)
\begin{equation}\label{eq:I6}
\|u(t)\|_2\le e^{CN}\|u(t)\|_{L^1(J)}
      + e^{CN+(M-cN^2)\Delta}\|u(t_0)\|_2.
\end{equation}

\subsection{Summation in time}

Let \(H=\min(S,(1+M)^{-1/2})\). Starting at \(T_0=S\), use \(T_{j+1}=T_j-L_j\), \(L_j=H/2^{j+1}\). On the last half of each interval apply \eqref{eq:I6} from \(T_{j+1}\) with \(N=\lceil K/L_j\rceil\) and propagate forward to \(T_j\) at cost \(e^{M(T_j-t)}\). All size and time conditions hold for \(K\) large. Average over that half. Since \(M L_j^2\le1\), writing \(A_j=\|u(T_j)\|_2\), we get
\[
 A_j\le e^{a/L_j}\int_{T_{j+1}}^{T_j}\int_J|u|
              +e^{-b'/L_j} A_{j+1},
 \qquad a=C'(K+1),\quad b'=cK^2/2-C'(K+1)
\]
with \(C'\) independent of \(K\). Fix \(K\) with \(b'\ge a\), multiply by \(e^{-a/L_j}\) and sum. The endpoint terms telescope since \(L_{j+1}=L_j/2\), and the final remainder vanishes by boundedness in \(C_tL^2\). This yields \eqref{eq:I1}.

Approximate any bounded real measurable potential by smooth real ones with the same bound converging a.e. The difference equation with source \((V_n-V)u\to0\) in \(L^2\) gives convergence in \(C_tL^2\), so \eqref{eq:I1} follows in full generality.

\subsection{Observation across a short distance}\label{ss:local}

We now work in a bounded interval \(D_0\) containing \([-1,1]\), with \(D=(-1,1)\). Let \(U_E\) denote evolution with a real potential \(V\) restricted to \(E\), with zero Dirichlet data. The observation and target intervals will be very close to each other, and far from both ends of \(D\).

\begin{lemma}\label{lem:local}
There are absolute constants \(B>A>100\) for which, with
\[
 a=A^{-2/3},\qquad J=(-.05a,-.03a),\qquad I=(0,a/5),
\]
the following holds for all sufficiently large integers \(n\). Put \(S=B/n\), assume \(|V|\le M=n^2/B\) on \((0,S)\times D_0\), and take \(u(t)=U_{D_0}(t,0)q\), \(q\in L^2(D_0)\). Then for \(S/2\le t\le S\),
\begin{equation}\label{eq:local}
 \|u(t)\|_{L^1(I)}
 \le e^{An/80}\|u(t)\|_{L^1(J)}+e^{-An/10}\|q\|_1.
\end{equation}
\end{lemma}

\begin{proof}
Take smooth real potentials first. We choose \(A\) large and then \(B\) sufficiently large depending on \(A\). Set \(\delta=1/(An)\), \(t_0=S/8\), \(\Delta=t-\delta-t_0\ge B/(3n)\). Write \(P_D\) for restriction. We apply the singular space argument to
\[
       K=U_D(t,t-\delta)\,P_D U_{D_0}(t-\delta,t_0).
\]
The final short evolution on \(D\) serves two purposes. It allows us to inject auxiliary boundary values from a nearby wall, and it introduces only an exponentially small error near the center.

\paragraph{Interpolation.}
For the first \(n\) left singular functions of \(K\) we claim
\begin{equation}\label{eq:sample}
 \sup_I |v|\le e^{C_0 A^{1/3}n}\|v\|_{L^1(J)}\qquad(v\in E_n),
\end{equation}
with \(C_0\) absolute. Use \(2n\) equally spaced centers \(p_i\) spanning the middle half of \(J\). Put
\[
 h=10^{-4}a/n,\qquad b=(1+2a)/\delta,\qquad
 t_i=t-(1-h/2-p_i)/b .
\]
Apply the moving interval construction above, now injecting on \((t_i-h/b,t_i)\) at the right endpoint of \(D\) and then moving left at speed \(b\). Indeed \(1+h/2-p_i<1+2a\), so these windows follow the restart. Consecutive centers differ by more than \(10h\). Use one fixed nonnegative smooth bump of maximum one supported compactly in the unit interval, rescaled to each window and multiplied by \(e^{1/(4\delta)}\).

Each column on \(I\cup J\) is at most
\[
 \exp\big(1/(4\delta)+M\delta-(1-a)^2/(4\delta)\big)
        \le e^{C A^{1/3} n}.
\]
In fact the heat response at distance \(d'\) from a unit step on a half-line is
\(\operatorname{erfc}(d'/(2\sqrt v))\le e^{-(d')^2/(4v)}\) at elapsed time \(v\). This follows by differentiating the Gaussian tail integral and then translating the integration variable in the tail. Multiply by the amplitude and \(e^{Mv}\) for comparison.

In the stationary interval the lower bound at departure on the middle third is \(c_A e^{1/(4\delta)}\), since \(1/(bh)\) is fixed for fixed \(A\) and \(Mh^2\le1\). The drift conjugation and the sine estimate above apply since \((t-t_i)/h^2\to\infty\) uniformly in \(i\). They give the lower bound there at arrival
\[
 c'_A\exp\left(\frac1{4\delta}-bh-\frac{b^2(t-t_i)}4
                        -M\delta-\frac{\pi^2\delta}{h^2}\right)
 \ge c'_A\exp[-C(1+Aa+1/(Aa^2))n].
\]
Here \(b^2(t-t_i)\le (1+2a)(1+a)/\delta\). Both \(Aa\) and \(1/(Aa^2)\) equal \(A^{1/3}\). The maximal integrated ordered minors \(d_j\), now on \(J\), therefore satisfy
\[
     d_{2n}\ge e^{-C A^{1/3}n^2},\qquad
     d_{n-1}\le e^{C A^{1/3}n^2}.
\]
The lower bound integrates the product over the middle thirds. Factors such as \((c'_Ah/3)^{2n}\) are absorbed by increasing the threshold for \(n\) after \(A\) is fixed. As before choose \(n\le j\le2n\) with \(d_{j-1}/d_j\le e^{C A^{1/3}n}\). Integrating \eqref{eq:I4} costs at most this ratio times \(j^2\) and the column upper bound. This proves \eqref{eq:sample}. Fix \(A\) with \(C_0 A^{1/3}< A/100\) and \((1-a)^2/4>1/5\).

\paragraph{Decay after restriction.}
Write \(G_v(r)=(4\pi v)^{-1/2}e^{-r^2/(4v)}\). For ordered \(X\) in \(D\) and \(Z\) in \(D_0\) the kernel of the \(n\)-th exterior power of \(P_D U_{D_0}(t-\delta,t_0)\) is bounded above by
\[
                  e^{nM\Delta}\det[G_\Delta(x_i-z_j)] .
\]
Indeed the free determinant on the line is nonnegative and dominates the free Dirichlet chamber kernel, by comparison on increasing intervals. The free interval kernels converge to the Gaussian there, as follows from the reflected Gaussian series (or from comparison with the Gaussian boundary values on the expanding walls). Apply chamber comparison with potential at most \(nM\). Squaring and enlarging the ordered input region to the line, we use
\begin{equation}\label{eq:gram}
 \int_{z_1<\cdots<z_n}\det[G_\Delta(x_i-z_j)]^2\,dZ
                 =\det[G_{2\Delta}(x_i-x_j)] .
\end{equation}
Expansion on the full product gives \(n!\) times the right side by Gaussian convolution. The square is symmetric and the ordered region removes exactly this factor.

Remove the scalar \((8\pi\Delta)^{-1/2}\) and row and column factors at most one. The remaining matrix has entries \(\exp(x_i x_j/(4\Delta))\). Its norm is at most \(n e^{1/(4\Delta)}\). Keeping \(m=\lfloor n/2\rfloor\) Taylor terms gives a matrix of rank at most \(m\) and error norm at most
\[
 n e^{1/(4\Delta)}(C/B)^m
\]
by \(m!\ge(m/e)^m\) and \(\Delta\ge B/(3n)\). The last \(n-m\) singular values obey the latter bound by restricting to the kernel of the approximation. Bound the determinant by the product, integrate in the ordered \(X\) region of volume at most \(2^n\), and take the square root for the Hilbert--Schmidt bound. Since the last evolution has exterior power norm at most \(e^{nM\delta}\), this gives
\[
 \sigma_n(K)\le\|\wedge^n K\|^{1/n}
 \le C\Delta^{-1/4}\sqrt n\,
   \exp\big(n+1/(8\Delta)\big)(C/B)^{m(n-m)/(2n)}
 \le e^{-2An}
\]
by first increasing \(B\), then \(n\). We used \(M(\Delta+\delta)\le n\).

\paragraph{The cost of the artificial walls.}
Set \(z=u(t_0)\). Gaussian comparison gives
\(\|z\|_2\le C t_0^{-1/4} e^n\|q\|_1\), and
\(|u(v,\pm1)|\le C t_0^{-1/2}e^n\|q\|_1\) for \(t-\delta\le v\le t\).
The difference of \(u(t)|_D\) and \(Kz\) has evolved only for time \(\delta\) from zero initial difference with these wall values. By the two step responses, on \(I\cup J\) it is bounded in absolute value by
\[
 C t_0^{-1/2}\exp\big(2n-(1-a)^2 An/4\big)\|q\|_1 .
\]
The steps have zero initial \(L^2(D)\) trace. Their squared spatial gradient norm is \(O(v^{-1/2})\) at elapsed time \(v\), so energy comparison permits the corner mismatch. Project \(Kz\) onto \(E_n\). Its complementary part has \(L^2\) norm at most \(e^{-2An}\|z\|_2\). Applying \eqref{eq:sample} and charging both errors on both intervals, even after multiplication by \(e^{An/100}\), proves \eqref{eq:local} for large \(n\). The bounded approximation argument after \eqref{eq:I6} gives the assertion for measurable \(V\).
\end{proof}

\subsection{Adding an increment on the interval}

\begin{proof}[Proof of Proposition~\ref{prop:add} in dimension one]
Fix the constants of Lemma~\ref{lem:local} and take \(\kappa_1=1/(2BA^2)\).
It suffices first to add \(F\in C_c^\infty(I)\) by acting on \(J\) in the translated coordinates of that lemma. Use the free nonlinear solution \(b\) starting at \(G+F\), defined on a fixed short interval by contraction in \(C_t\mathcal C\). Fix an upper bound for it there. For \(S=B/n\) and \(R=e^{An}\), \eqref{eq:secant} gives \(M_R\le n^2/B\) for large \(n\). The difference we wish to control has initial value \(-F\).

For any real potential of size at most \(n^2/B\), let \(u\) be the observed solution in Lemma~\ref{lem:local}. On the last half of the time window,
\[
 |(\langle F,u(t)\rangle)'|
  \le(\|F''\|_\infty+M\|F\|_\infty)\|u(t)\|_{L^1(I)} .
\]
Integrate up to \(S\), average the starting time over that half, and use \eqref{eq:local}. Since \(S^{-1}+M=O(n^2)\), for large \(n\)
\begin{equation}\label{eq:onecost}
 |\langle F,u(S)\rangle|
       \le e^{An/40}\int_0^S\int_J|u|
                       + e^{-An/20}\|q\|_1 .
\end{equation}
This estimate holds simultaneously for all those potentials.

For the forward coefficient \(a_1\) of Lemma~\ref{lem:cap}, set \(V(t)=a_1(S-t)\). Extend the real functional on pairs \((u|_{(0,S)\times J},q)\) given by \(\langle F,u(S)\rangle\) by Hahn--Banach with the weighted sum norm on the right of \eqref{eq:onecost}. By \(L^1\) duality its two densities have respective bounds \(e^{An/40}, e^{-An/20}\). Use the first density reversed in time as \(v\). The forward solution from \(-F\) then satisfies
\[
 \langle z(S),q\rangle=-\langle F,u(S)\rangle+
            \int_0^S\int_J v(S-t)u(t),
\]
by the polarized energy identity. Hence \(z(S)\) is the negative of the second density. Moreover
\[
        e^{M_R S}(\|F\|_\infty+S e^{An/40})<R
\]
for large \(n\), since \(M_R S\le n\). Lemma~\ref{lem:cap} gives the true nonlinear difference. Adding \(b\) produces a bounded trajectory from \(G\), continuous into \(\mathcal C\) by the heat formula, with terminal error at most \(e^{-An/20}+\|b(S)-G-F\|_\infty\to0\).

Translate the coordinate origin to \(1-a/10\) in the unit ball. The translated \(J\) has closure inside the ball, and the translated \(I\) straddles its right endpoint. The required closed interval of radius one lies inside \(\Omega\). Reflect at the origin of the ball for its left endpoint. These two patches and the open unit ball cover the enlargement with \(c_1=a/20\). A finite partition of unity, the direct pulse inside the ball and successive additions from the actual states prove the proposition.
\end{proof}

\section{An oscillation on a moving tube}\label{sec:tube}

We prove Proposition~\ref{prop:add} for \(d\ge2\) in its normalized geometry. We shall work on a tube whose boundary moves out of this ball and then retreats. The motion lets us change a comparison function while its change is hidden inside the tube. To realize the change by a true solution we must match both the value and the normal derivative on the moving surface. Prescribing both to a parabolic equation on one side alone would give an ill-posed problem. Instead we construct one correction on a strip meeting both sides of the surface and solve a forward problem in the exterior.

\subsection{The region swept by the tube}\label{ss:swept}

Write \(g\) for the starting state of an addition and \(F\) for the desired increment.

We first use \(g\) with bounded continuous second derivatives on the compact interior region of the construction. For a general continuous datum, evolve by the unforced nonlinear equation for a sufficiently short initial interval. The semigroup is strongly continuous on \(C_0\) and the integral equation is a contraction on a bounded ball on a short time interval. At positive time local parabolic regularity gives the required interior smoothness (Appendix~\ref{app:analysis}). The pulse can start from this actual smoothed datum. Thus the initial replacement only changes the specified terminal accuracy by a prescribed small amount.

Fix a sphere of codimension two and radius \(R_0\) in the hyperplane \(\mathbb R^{d-1}\) centered at the origin. For \(d=2\) use either component of the zero-sphere. Write
\[
 X=((R_0+\rho\cos\theta)\xi,\rho\sin\theta),\qquad
 \xi\in S^q,\qquad q=d-2,\qquad j=R_0+\rho\cos\theta .
\]
The metric is \(d\rho^2+\rho^2d\theta^2+j^2 g_{S^q}\). In \(d=2\) drop \(\xi\) and all terms on the last factor. In particular, the normal angle has no poles. Introduce two small positive geometric constants \(r,D\). Their order of choice is specified below. Take \(R_0=1-r\), so the near side \(\rho<r\) of the tube is inside the actuator for all angles. The moving interface is \(\rho=a(t)=r\exp(m(t))\), where
\[
 m(t)=-(D/8)\cos(2\pi t/\tau),\qquad 0\le t\le\tau.
\]
Here \(\tau\) is fixed before taking the large integer angular frequency \(s\). All formulas below involving \(s\to\infty\) allow the starting threshold to depend on \(f,g,\tau\) and all fixed amplitudes. Make \(r,D<1/20\).

It suffices to prove the proposition for smooth increments supported compactly in
\[
                    r e^{-D/20}<\rho<r e^{D/20}.
\]
Such patches rotated about the origin cover the closed annulus from 1 to \(1+c_d\), where \(c_d=rD/50\). Indeed align the point with an equatorial ray, so \(\rho=|X|-R_0\). Finitely many suffice. Together with the original ball they admit a partition of unity on the support of the increment. In the ball itself we may add directly by short forcing. We thus fix just one tube and a function \(F\) in the indicated band. Choose a smooth function \(\vartheta(t)\) rising from 0 to 1 in a small central portion of the time interval where \(m(t)>D/12\). The function
\[
 G(t,X)=g(X)+\vartheta(t)F(X)
\]
on this tube has bounded size and spatial derivatives independent of \(\tau\). Its time derivative is zero on the moving exterior \(\rho\ge a(t)\). The formula only specifies the comparison function. We solve the exterior heat equation with the true initial datum.

\subsection{The scaled equation}\label{ss:scaled}

Until we return to the physical equation, \(x,y\) denote coordinates, and \(u\) denotes a normalized state. We use an integer angular frequency \(s\) and coordinates
\[
 x=s\log(a(t)/\rho),\quad y=s\theta,\quad
 \Sigma=(s R_0/r) S^q,\quad w=t s^2/r^2,\qquad h=1/s,\quad N=Ds.
\]
Write \(\Sigma\) for the scaled sphere, with the same parameter \(\xi\). Treat \(y\) as periodic of length \(2\pi s\) and for auxiliary equations \(w\) as periodic of length \(\tau s^2/r^2\). Multiplying \(P=\partial_t-\Delta_X\) by \(\rho^2/s^2\) gives
\begin{equation}\label{eq:A1}
\begin{split}
 \mathcal P={}&-\partial_x^2-\partial_y^2-c_\Sigma\Delta_\Sigma+c_t\partial_w\\
 &+h\frac{q\rho}{j}\big(\cos(y/s)\partial_x+\sin(y/s)\partial_y\big)
       +h\rho^2 m'(t)\partial_x,\\
 c_\Sigma={}&(\rho R_0/(rj))^2,\qquad c_t=(\rho/r)^2 .
 \end{split}
\end{equation}

The identity follows from \(j^{-q}\operatorname{div}(j^q\nabla)\) on the normal plane and the time derivative at fixed physical point. On \(|x|\le 2N\) the principal coefficients are within \(C_d(r+D)\) of 1 and the drift is \(o_s(1)\). The scaled metric has uniformly controlled coordinate charts on unit balls. The equation for physical state \(A u\), with amplitude \(A\ge1\) fixed, is
\(\mathcal P u=\rho^2 f(Au)/(As^2)\).

Fix a finite exponent \(p>\max(4,d+2)\) depending only on \(d\). We use \(L^p_{\rm uloc}\) and \(W^{2,1}_{p,\rm uloc}\) in the scaled variables, taking the supremum over boxes of spatial radius one and time length one, with one-sided boxes at the ends of a strip. The latter includes spatial derivatives through order two and the first time derivative. Use intrinsic spatial derivatives or uniform local coordinates. Finite changes of box size give equivalent norms by covering. Parabolic embedding gives a uniform bound on the function and its spatial first derivatives, with a Hölder modulus on smaller boxes. For a logarithmic radial coordinate \(L\) and a fast angle \(\Theta\) of period \(2\pi\) we similarly use ordinary elliptic norms on unit intervals times the full circle. Using the full circle costs only a fixed factor.

A weight on a Sobolev norm below multiplies each derivative after differentiation. All our weights have bounded ratios on unit intervals when used for local estimates.

\subsection{Two growth rates}

Where we match the two solutions the principal oscillation on the interface will be \(A\cos y\). In the interior its normalized value will be exactly \(e^L\cos Y\) in deformed spatial coordinates \((L,Y)\), with no deformation in time or on \(\Sigma\). The key identity is
\[
 \left|\nabla_{L,Y}(e^L\cos Y)\right|=e^L.
\]
Thus a change of order one in the state can be produced by moving its level sets by a distance of order \(e^{-L}\). This will allow us to keep the value of the reaction fixed in the new coordinates even when its derivative is large.

The principal field grows like \(e^L\), with a small change of its logarithmic slope. Analytic slow variables control the errors of solving its equation. The perturbation measured in physical units divided by \(A\) is allowed to grow like \(e^{\alpha L}\), \(\alpha=1/4\), for \(L>0\). Quadratic terms after division by \(e^L\) then decay like \(e^{-L/2}\). In the exterior the perturbation decays like \(e^{-\gamma|L|}\) with \(\gamma=1/10\) as an admissible rate.

The inverse in Section~\ref{sec:inverse} will solve the correction equation exactly with zero right hand side on the exterior. This distinction matters. The interior error at the start of the iteration need only be small enough for a contraction, whereas the terminal error after the pulse must be arbitrarily small. The latter will be estimated entirely on the exterior. A fixed increment and datum become small relative to the amplitude \(A\) by taking \(A\) large. Then we take \(\tau\) short and finally \(s\) large.

\section{The principal oscillation}\label{sec:principal}

We first construct the oscillation on the interior strip \(0\le L\le N=Ds\). It is independent of the spherical variable and will satisfy the equation up to an exponentially small error away from \(L=0\). We use the logarithmic radial variable and the polar angle twice, as coordinates in which the oscillation has a prescribed form and as physical coordinates to be found.

\subsection{A change of coordinates}

Set \(\sigma=2\pi t/\tau\) and let \(\theta=Y/s\) denote the undeformed slow angle. We now write the physical polar angle as \(y/s\). Temporarily regard \(\Theta=Y\bmod 2\pi\), \(\theta\), and \(\sigma\) as independent variables on circles of length \(2\pi\). In particular a derivative in \(Y\) becomes \(\partial_\Theta+h\partial_\theta\). Use \(0\le L\le N\). Constants in the choices of small geometric thickness and spectral widths below can depend on \(p,d\). They are independent of \(A,\tau,g,f\).

We separate the first angular harmonic of a change in the field. Its two coefficients describe a translation in the coordinate plane. The other harmonics can be realized by a displacement in the gradient direction.

At fixed time and \(\xi\) prescribe the physical scaled coordinates
\begin{equation}\label{eq:D1}
(x,y)=(L,Y)+\mathbf c(L,\theta,\sigma)+n(\Theta)z(L,\Theta,\theta,\sigma),
 \qquad n(\Theta)=(\cos\Theta,-\sin\Theta),
\end{equation}
and the normalized state \(u=e^L\cos\Theta\). Here \(\mathbf c=(\mathbf c_1,\mathbf c_2)\), \(\mathbf c(0)=0\), and \(z\) is orthogonal to the first angular harmonic in \(\Theta\). We use \eqref{eq:D1} on the diagonal \((\Theta,\theta)=(Y,Y/s)\) only after the estimates. The displacement \(H=\mathbf c+n z\) need not be bounded independently of \(s\), but its first spatial derivatives and \(hH\) will be small.

The pullback of a spatial derivative \(\partial_{x_i}\), for \((x_1,x_2)=(x,y)\), is \(\sum_j (J^{-1})_{ji}\partial_j\), where \(\partial=(\partial_L,\partial_\Theta+h\partial_\theta)\) and \(J_{ij}=\delta_{ij}+\partial_j H_i\). The pullback of \(\partial_w\) is \((2\pi r^2 h^2/\tau)(\partial_\sigma-(J^{-1}H_\sigma)\cdot\partial)\). Insert these formulas into \eqref{eq:A1} and subtract the right hand side, then divide by \(e^L\), to obtain a residual \(\mathcal R(\mathbf c,z)\). All explicit geometric coefficients are evaluated at
\[
 \rho=r e^{m(t)-h(L+H_1)},\qquad y/s=\theta+hH_2.
\]
There is no spherical derivative in this computation. The only reaction input is the fixed function
\begin{equation}\label{eq:D2}
b_s(L,\Theta)=\frac{f(Ae^L\cos\Theta)}{A s^2 e^L},\qquad
 \mu_s=\sup_{0\le L\le N,\Theta}|b_s(L,\Theta)|,\qquad
 \limsup_{s\to\infty}\mu_s\le D^2\Lambda(f).
\end{equation}
Indeed for any \(c>\Lambda(f)\) one has
\(|f(v)|\le C_{c,f}+c|v|\log^2(2+|v|)\). Use \(|v|\le Ae^L\), divide by \(A s^2 e^L\), and note that \(s^{-1}\log(2+Ae^{Ds})\to D\) for every fixed \(A\). This controls both signs, including all the zeros of the oscillation. Put
\(\epsilon_s=\mu_s+h+h/\tau\). We will require a fixed small upper bound on \(\epsilon_s\). The displacement affects the factor \(\rho^2\), never the argument of \(f\).

Ignoring slow derivatives, drift and reaction, linearization at zero displacement gives
\begin{equation}\label{eq:D3}
\mathcal B(\mathbf c,z)=(\mathbf c_1''+2\mathbf c_1')\cos\Theta
 -(\mathbf c_2''+2\mathbf c_2')\sin\Theta+((\partial_L+1)^2+\partial_\Theta^2)z.
\end{equation}
Indeed at a fixed physical point the state variation is \(-e^L(\mathbf c_1\cos\Theta-\mathbf c_2\sin\Theta+z)\), and the base state is harmonic. Differentiating the residual at the displaced point adds zero.

\subsection{An inverse with decreasing radius of analyticity}\label{ss:fast}

We will have to integrate a first harmonic over an interval of length \(Ds\). A small loss of analyticity in the two slow variables pays for derivatives of this integral. No analyticity is assumed in \(L\) or \(\Theta\).

Write \(m_*=|k|+|n_0|\) for the sum of absolute Fourier indices in \((\theta,\sigma)\). Fix \(a_0>0\) small, for example \(1/10\). Use the radius \(\mathfrak a(L)=a_0-\beta L/s\), with \(\beta\) a large constant and \(D\beta<a_0/2\). For a field \(B\) let
\[
 \|B\|_{\mathcal Y}=\sum_{k,n_0}\sup_{I}
      \|e^{\mathfrak a(L)m_*} B_{k,n_0}\|_{L^p(I\times S^1_\Theta)} .
\]
Here \(I\) runs over unit subintervals. The corresponding norm on \(W^{j,p}\) puts the weight after each indicated fast derivative. On a function independent of \(\Theta\) use the interval norm. Restrict unknowns to \(m_*\le\eta s\) and denote the projection by \(\Pi\). Primes indicate \(L\) derivatives. The unknown norm \(\mathcal X\) is the sum of the first order norm of \(\mathbf c'\) and the second order norm of \(z\). In the following estimates \(\beta\eta\) is smaller than a fixed sufficiently small constant. On unit intervals the relative weight for every retained coefficient is then bounded by 2. Thus the weighted sums of local sup norms of \(\mathbf c',z,\partial_Lz,\partial_\Theta z\) are controlled by \(\mathcal X\), by two-dimensional Sobolev embedding.

In products one may instead use the supremum of the pointwise weighted coefficients on each interval and sum outside the supremum. The triangle inequality for indices and convolution give multiplication into \(\mathcal Y\) with one \(L^p\) factor and all others in this weighted supremum norm. This latter norm is a Banach algebra even for untruncated products.

We choose the inverse of \eqref{eq:D3} as follows. For the first harmonic solve \(v'+2v=g\), \(v(0)=0\), for each signed component of \(\mathbf c'\), then integrate from 0. For \(z\) extend the projected input by zero through the ends and invert the fast operator on the full cylinder, dropping harmonics \(\pm1\). The constant mode kernel is \(L e^{-L}\mathbf1_{L>0}\). For \(|j|\ge2\) the roots are \(-1\pm |j|\), so the absolute value of the two-sided kernel is
\[
 (2|j|)^{-1}e^{-L-|j||L|}.
\]
For a single forcing block of length one, the \(L^2\) solution norm on any unit interval at distance \(l\) is bounded by \(C e^{-c l}\) times the input \(L^2\) norm, by Parseval and these kernels. The same bound in \(W^{2,p}\) with input \(L^p\) follows on slightly smaller intervals by the constant coefficient interior elliptic estimate. More explicitly, first take \(W^{2,2}\) on an enlarged box, use its two-dimensional \(L^\infty\) embedding, then take \(W^{2,p}\) on the smaller box. Enlargements change the exponential bound only by constants. Summing the blocks, the loss of the analytic weight is at most \(e^{\beta\eta(l+2)}\), absorbed by the exponential decay. This gives a bounded right inverse \(\mathcal T\) from projected \(\mathcal Y\) to \(\mathcal X\), norm \(C_p\) independent of the long interval. The same reasoning applies to the first harmonic first order kernel.

In addition, in the weighted supremum norm denoted by \(\mathcal U\),
\begin{equation}\label{eq:D4}
\|h\mathbf c\|_{\mathcal U}\le C D\|(\mathbf c,z)\|_{\mathcal X},\qquad
 \|h(\partial_\theta,\partial_\sigma)\mathbf c\|_{\mathcal U}
       \le (C/\beta)\|(\mathbf c,z)\|_{\mathcal X}.
\end{equation}
The second inequality uses \(\int_0^L (m_*/s)\exp(-\beta m_*(L-v)/s)\,dv\le1/\beta\). A second scaled slow derivative costs at most \(\eta\) times the second bound. A scaled slow derivative on \(\mathbf c'\) or on \(z\) and its fast derivatives costs at most \(\eta\) in the same norm as the undifferentiated factor. These estimates do not assume uniform analyticity in \(L\).

\subsection{Solving the projected equation}\label{ss:project}

In a sufficiently small fixed ball of radius \(b\) in \(\mathcal X\), the preceding bounds and the pullback formulas imply
\begin{equation}\label{eq:D5}
\begin{split}
 \|\mathcal R(0,0)\|_{\mathcal Y}&\le C(\mu_s+h+h/\tau),\\
 \operatorname{Lip}_{\mathcal X\to\mathcal Y}(\mathcal R-\mathcal B)
 &\le C\left(b+\eta+\beta^{-1}+\mu_s+h+h/\tau\right).
\end{split}
\end{equation}
For detail, the spatial second-order part applied to \(e^L\cos\Theta\), divided by \(e^L\), is a sum of rational functions of \(\partial H\) with smooth trigonometric factors, plus such coefficients times a single second spatial derivative of \(H\). This follows by differentiating \(J^{-1}\) once. The power series about \(J=I\) converge in \(\mathcal U\). Terms of degree at least two have Lipschitz bound \(Cb\). Linear terms with no slow derivative give \eqref{eq:D3}, and the remaining linear terms are bounded by \eqref{eq:D4} and the band limit.

The time derivative is linear in \(h^2 H_\sigma/\tau\) with bounded coefficients, giving \(O(h/\tau)\) in the Lipschitz bound. The factors \(e^{m(t)}\), \(\cos(\theta+hH_2)\) and \(e^{-hH_1}\) have uniformly bounded \(\mathcal U\) norms from their power series and \eqref{eq:D4}. Also \(1/j\) has such a bound by the geometric series since \(r\) is small. Thus the drift and reaction terms have the bounds in \eqref{eq:D5}, including the differences in their geometric factors.

Choose \(\beta\) large, \(\eta\) small with \(\beta\eta\) small, \(D\) small and the ball radius \(b\) small. For sufficiently small \(\epsilon_s\) the following map is a contraction of that ball into itself by \eqref{eq:D5} and the bound on \(\mathcal T\).
\[
 (\mathbf c,z)=-\mathcal T\Pi(\mathcal R(\mathbf c,z)-\mathcal B(\mathbf c,z)).
\]
This gives \(\|(\mathbf c,z)\|_{\mathcal X}\le C\epsilon_s\), \(\Pi\mathcal R=0\). Only indices \(m_*>\eta s\) remain, each with weight at least \(e^{a_0\eta s/2}\). On the diagonal the normalized residual \(\mathcal R|_{\rm diag}\) has \(L^p_{\rm uloc}\) norm \(O(e^{-a_0\eta s/2})\). Indeed each fast \(\Theta\) coefficient function is evaluated at \(Y\) on intervals of bounded length, and the slow Fourier factors have modulus one. Summation is absolute in the indicated norms. Choose \(D\) yet smaller so that
\begin{equation}\label{eq:D6}
4D<a_0\eta/2.
\end{equation}
The residual in physical amplitude units, even after multiplication by \(e^L\) and by \(e^{L}\) again, is then exponentially small in \(s\). The fast and slow variables on the diagonal are periodic since \(s\) is an integer. Real conjugacy symmetry is respected by projection and inversion.

Let \(H_0\) equal \(H\) times a smooth function of \(L\) that is zero for \(L\le 2\) and one for \(L\ge3\), extended by zero toward the exterior. Since \(\mathbf c(0)=0\), the cutoff creates only \(O(\epsilon_s)\) residual in ordinary scaled units there. In particular
\[
 \|hH_0\|_\infty+\|\nabla H_0\|_\infty+
 \|(\nabla^2 H_0,\partial_w H_0)\|_{L^p_{\rm uloc}}\le C\epsilon_s.
\]
All slow Fourier coefficient bounds used here hold with a fixed positive radius independent of \(L,s,\tau\), for instance \(a_0/3\). The spatial gradient is in \((L,Y,\Sigma)\). The exterior base displacement is zero. The location of the cutoffs is fixed in the scaled coordinates.
The estimates on the diagonal also hold for weak derivatives calculated by the displayed pullback rules. Indeed the unknowns have finite slow spectra. Smooth approximation in the fast variables gives convergence in their Sobolev norms and in the sup norms of first derivatives. Translation in each fast period and summation of the absolutely convergent slow expansions give the indicated local bounds on products.

\section{A correction on both sides of the surface}\label{sec:inverse}

The correction can grow more slowly than the principal oscillation in the interior. It must decay on the other side of the interface. We arrange both properties by using two exponential weights. For a given weight the conjugated heat operator can have a zero in its Fourier symbol. We choose the weight according to the tangential frequencies, leaving room for their subsequent shifts under multiplication by the coefficients.

We begin with the flat operator
\[
 \mathcal H=\partial_w-\partial_L^2-\partial_Y^2-\Delta_\Sigma .
\]

We work on the product with \(L\in\mathbb R\), the circles for \(Y,w\) of Section~\ref{ss:scaled} and the scaled sphere. In the unit box norms of Section~\ref{ss:scaled}, weights still multiply the derivatives after differentiation.

\subsection{The estimate on the strip}\label{ss:strip}

On \([-N,N]\) consider a scalar operator \(\mathcal M=\mathcal H+\mathcal D\). The coefficients of \(\mathcal D\) are independent of the point on \(\Sigma\) and are sums over \(a,b\in\mathbb Z\) of terms of the form
\[
 d_{ab}(L,\Theta)e^{i(aY/s+b\sigma)},\quad
 \Theta=Y\bmod 2\pi,\quad \sigma=2\pi t/\tau .
\]
The allowed derivatives are \(1,\partial_L,\partial_Y,\partial_L^2,\partial_L\partial_Y,\partial_Y^2,\Delta_\Sigma,\partial_w\), with coefficients on the left. Denote by \(\epsilon\) the sum, over all terms and Fourier indices, of the following norms times \(e^{a_1(|a|+|b|)}\), with fixed \(a_1=a_0/4\). For order two and time derivatives use \(L^\infty\) in \((L,\Theta)\), and for order at most one use \(L^p_{\rm uloc}\) there. Extend \(\mathcal D\) by zero beyond the ends. The assembled coefficients are real. No smoothness in \(L,\Theta\) is imposed.

Take the norms below on \(-N\le L\le N\) with all the tangential variables as above. We use the full line in \(L\) only to construct the inverse. The weights multiply each derivative after differentiation.
\begin{equation}\label{eq:E2}
\begin{gathered}
 \|F\|_F=\|w_F F\|_{L^p_{\rm uloc}},\qquad
 \|v\|_Z=\sum_{j=0}^2\|w_Z\nabla^j v\|_{L^p_{\rm uloc}}+\|w_Z\partial_w v\|_{L^p_{\rm uloc}},\\
 w_F(L)=\begin{cases}e^{-L/4}&L<0,\\1&L\ge0,\end{cases}
 \qquad w_Z(L)=\begin{cases}e^{-L/8}&L<0,\\e^{-L/4}&L\ge0.\end{cases}
\end{gathered}
\end{equation}
Weak derivatives are taken across \(L=0\).

\begin{lemma}\label{lem:strip}
For sufficiently small \(\epsilon,D>0\) and sufficiently large \(s\) there is a real linear right inverse on the strip satisfying
\begin{equation}\label{eq:F2}
        \mathcal M\mathcal J F=F,\qquad \|\mathcal J F\|_Z\le C\|F\|_F .
\end{equation}
No boundary conditions are imposed at \(\pm N\). The smallness thresholds and \(C\) depend only on \(p,d,a_1\). The threshold on \(s\) can also depend on the fixed geometry and \(\tau\).
\end{lemma}

\subsection{Tangential multipliers}\label{ss:mult}

We use orthonormal modes \(l^{-1/2}\exp(2\pi i n x/l)\) on a circle of length \(l\). In Euclidean Fourier inversion the transform has phase \(-ix\cdot\zeta\) and the inverse has factor \((2\pi)^{-n}\).

Let \(k\) and \(\varpi\) be physical Fourier frequencies for \(Y,w\) and let \(\lambda\) be the frequency of \(\sqrt{-\Delta_\Sigma}\). All are in scaled units. For a smooth cut in \((k/K,\lambda/K,\varpi/K^2)\), even in the middle entry and with fixed compact support, the kernel is bounded by
\begin{equation}\label{eq:E1}
C_m K^{q+3}(1+K d_Y+K d_\Sigma+K^2 d_w)^{-m}.
\end{equation}
Here the distances are intrinsic, \(K\ge K_0>0\) fixed from below, and the radii and periods tend to infinity. The constants use finitely many seminorms of the cut and are independent of the radii once each scaled length times its frequency scale exceeds one. Without the sphere use just the two Fourier variables.

The diagonal spectral projector up to frequency \(B\) on a sphere of radius \(R\) has constant diagonal at most \(C_q(B+1/R)^q\). This follows by summing multiplicities up to degree \(BR\) and dividing by volume. Indeed degree \(l\) has eigenvalue \(l(l+q-1)/R^2\), and harmonic homogeneous polynomials have dimension \(\binom{q+l}l-\binom{q+l-2}{l-2}\) with zero second term for \(l<2\), by the harmonic decomposition of polynomials. This includes \(q=1\). The circle counts have the same elementary bound. Consequently for any multiplier decaying as a sufficiently high power in the scaled variables the kernel is bounded by its weighted supremum times \(C K^{q+3}\), by Cauchy--Schwarz in the product eigenbasis. For details of the spherical count and propagation used here see Appendix~\ref{app:sphere}.

For off-diagonal decay use Fourier inversion in the three scaled frequency variables, with cosine in the middle. The other two exponentials translate on circles. The spherical wave cosine has propagation distance at most the absolute wave time, by integrating the local wave energy on shrinking metric balls (the lateral flux is bounded by the energy density). If one of the three scaled distances is large, smoothly cut the corresponding Fourier integration variable at half that distance. The small-time part is zero near the point of evaluation by propagation. For the remaining part integration by parts in the Fourier variables bounds its multiplier in the same weighted supremum by any inverse power of the large distance, by rapid decay of the Fourier transform. This proves \eqref{eq:E1}.

We need two variants. Omitting a circle drops its contribution to the exponent and distance. Adding the real variable \(L\) at scale \(K\) gives one extra factor \(K\) and includes \(K|L-L'|\) in the distance, by ordinary Fourier inversion and integration by parts. For \(K\ge1\) all these cuts have uniformly bounded operator norms on \(L^p_{\rm uloc}\). Indeed row and column integrals of the absolute kernel are bounded, by volume growth. Between unit boxes they gain any inverse power of one plus the distance of the centers by using more decay in \eqref{eq:E1}. H\"older against the absolute kernel followed by integration gives the same operator bound on each pair. Sum over a unit cover of bounded overlap, with polynomially many boxes in each ball by the upper volume bound and a uniform lower bound on unit volumes. These observations also apply to a family of cuts bounded in each fixed smooth seminorm.

\subsection{Choosing the exponential weight}

\begin{proof}[Proof of Lemma~\ref{lem:strip}]
Write \(\zeta,k,\lambda,\varpi\) for the frequencies of \(L,Y,\Sigma,w\) respectively. In particular \(k\in s^{-1}\mathbb Z\), \(\varpi\in (2\pi r^2/(\tau s^2))\mathbb Z\). Omit the sphere when \(q=0\), setting \(\lambda=0\). For \(\beta_1=1/8,\ \beta_2=1/4\), conjugation gives the symbol
\[
 P_\beta=\zeta^2+k^2+\lambda^2-\beta^2+i(\varpi-2\beta\zeta)
 \quad\text{of }e^{-\beta L}\mathcal H e^{\beta L}.
\]
A zero requires \(|\zeta|\le\beta\) and
\[
        B_\beta(k,\lambda,\varpi)
           :=k^2+\lambda^2+\varpi^2/(4\beta^2)-\beta^2=0 .
\]
Choose a smooth cutoff \(0\le\rho_*\le1\), equal to one for \(|v|\le .005\), zero for \(|v|\ge .01\). Define
\[
 \chi_2=\sum_{\ell\in\mathbb Z}\rho_*(B_{\beta_1}(k+\ell,\lambda,\varpi)),
 \qquad \chi_1=1-\chi_2 .
\]
On the support of \(\chi_j\),
\begin{equation}\label{eq:avoid}
 \big|B_{\beta_j}(k+\ell,\lambda,\varpi)\big|\ge .005
                         \quad\text{for every }\ell\in\mathbb Z .
\end{equation}
Indeed a contributing translate for \(\chi_2\) has \(|k+\ell|<.17\), hence is unique. There \(B_{\beta_1}-B_{\beta_2}\ge3/64\), and all other translates have \(|k+\ell|>.83\). The assertion for \(\chi_1\) follows from the cutoff. Both multipliers act boundedly on \(L^p_{\rm uloc}\). In fact \(\chi_2\) is periodic of period one in \(k\), smooth, compactly supported in \((\lambda,\varpi)\) and even in \(\lambda\). Its Fourier series in \(k\) acts by translations by \(2\pi\) times integers in \(Y\), with multipliers in the other two variables whose smooth seminorms decrease faster than any power of the index. Apply the preceding bounds and sum.

Take \(\psi_\beta\) smooth, one near all zeros of \(P_\beta\), supported where \(|B_\beta|<.002,\ |\zeta|<1\), even in \(\lambda\) and invariant under simultaneous reversal of signed frequencies. On the full line in \(L\) use \(R_\beta\) with symbol
\[
                           (1-\psi_\beta)/P_\beta ,
\]
extended by zero near the zeros. This maps inputs supported on the finite strip with local \(L^p\) bound to \(W^{2,1}_{p,\rm uloc}\), with uniform norm. To see the bound without derivatives, use a compact smooth cutoff at low frequencies and a smooth dyadic partition at parabolic scales \(K=2^j\) above it. On each high shell write the frequencies as \((K\zeta',Kk',K\lambda',K^2\varpi')\). The rescaled leading symbol \((\zeta')^2+(k')^2+(\lambda')^2+i\varpi'\) is bounded away from zero on the fixed annulus. The rescaled multiplier therefore has every fixed seminorm \(O(K^{-2})\). The resulting bounds are summable. For derivatives use the equation with right side \((1-\psi_\beta)F\) and the local estimate \eqref{eq:L1}, undoing conjugation on an enlarged unit box relative to its center. The sphere charts and time periods are uniform at large \(s\). This reasoning applies first to smooth normal data with compact support and finite tangential expansions. At fixed scales approximate the input in global \(L^p\) and \(L^2\) by such data, by smoothing and polynomial and trigonometric approximation on compact sets. The kernel bounds and \eqref{eq:L1} for differences give the claim and the equation in the limit. The \(L^2\) multiplier identity follows also by ordinary Fourier inversion on the line, first for smooth data.

\paragraph{The perturbation series.}
Extend \(F\) by zero. In part \(j\), take \(\beta=\beta_j\), start with \(f_0=e^{-\beta L}\chi_j F\), and apply \(R_\beta\). Then iterate
\[
 f_{\rm next}=-e^{-\beta L}\mathcal D e^{\beta L}R_\beta f_{\rm current}
\]
expanding each multiplication by its slow indices \((a,b)\). Every input is supported on the strip. Its descendants are indexed by the successive choices of slow indices. The initial local norm is at most \(C\|F\|_F\) by \eqref{eq:E2}. The sum of operator bounds at each step, weighted by \(e^{a_1(|a|+|b|)}\), is at most \(C\epsilon\). Indeed conjugation just replaces \(\partial_L\) by \(\partial_L+\beta\). For lower order terms use the uniform embedding into bounded functions with bounded spatial gradient and the local \(L^p\) coefficient bound after periodic repetition in \(Y\). Choose \(C\epsilon<1/2\).

Retain only strings of indices satisfying
\[
                     \sum(|a|+|b|)\le s/1000 .
\]
A fast coefficient preserves \(k\bmod1,\lambda,\varpi\). For the first assertion use the finite cyclic group generated by translation by \(2\pi\) on the circle of length \(2\pi s\). Its character projections are finite sums, so multiplication by a fast periodic function preserves each class even for rough coefficients. The spherical operator involved is the Laplacian and the coefficients are independent of the sphere point. All support assertions can be checked in \(L^2\) at fixed scales. In particular lower order coefficients can first be truncated and then multiplied against bounded fields on the finite strip, with convergence in \(L^2\). The inverse step and differentiation in \(L\) do not change the tangential support.

The slow factors shift \(k,\varpi\) by \(a/s,2\pi b r^2/(\tau s^2)\). For \(s\ge 2\pi r^2/\tau\) the total absolute shift is at most \(.001\). In the region \(|B_\beta|\le .005\), both partial derivatives in \(k,\varpi\) have absolute value below 2. By \eqref{eq:avoid} no retained input can meet \(|B_\beta|<.002\), even after any integer translations in \(k\). Thus \(P_\beta R_\beta\) acts as the identity on each retained input.

Sum \(R_\beta\) applied to these inputs, undo conjugation and sum over \(j\) to obtain \(\mathcal J_0 F\). The series converges absolutely with \(\|\mathcal J_0 F\|_Z\le C\|F\|_F\), since \(w_Z(L)e^{\beta L}\le1\). In the equation the only errors come from the first discarded descendants. Before undoing conjugation their total local norm is at most \(Ce^{-a_1s/1000}\|F\|_F\), by the weighted geometric series. Returning to the source norm costs at most \(e^{N/4}\). Impose
\begin{equation}\label{eq:E3}
                              D/4<a_1/1000 .
\end{equation}
Then \(\|\mathcal M\mathcal J_0-I\|_{F\to F}<1/2\) for large \(s\). Composing \(\mathcal J_0\) on the right with the inverse of \(\mathcal M\mathcal J_0\) by a norm convergent series proves \eqref{eq:F2}. Take the real part on real data. The output is a single Sobolev function across \(L=0\).
\end{proof}

\section{The nonlinear equation in the new coordinates}\label{sec:nonlinear}

We now join the two constructions. Close to the interface we add the correction \(v\) to the field itself. Farther in, we use the same \(v\) to move the coordinates. The two operations have the same first variation at the undeformed harmonic field, but only the second leaves the argument of \(f\) fixed at large amplitudes.

\subsection{The two forms of the correction}

Keep \(u\) normalized by \(A\) and \(H_0\) from Section~\ref{ss:project}. Let \(\zeta(L)\) be a smooth cutoff zero through 1 and one from 2 onward. For \(L\ge0\) use the following deformed coordinates and state, where \(e\) is a prescribed extension supported in \(0\le L<1\).
\begin{equation}\label{eq:F3}
\begin{split}
 (x,y)&=(L,Y)+H_0-\zeta(L)e^{-L} n(Y)v,\\
 u\ \text{in these coordinates}&=e^L\cos Y+(1-\zeta(L))v+e .
 \end{split}
\end{equation}
In particular the coordinates are unchanged through \(L=1\). At zero base displacement and \(v=0\), variation of the state at a fixed physical point equals \(v\) for any choice of \(\zeta\). The displacement part contributes \(\zeta v\) because \(\nabla(e^L\cos Y)=e^L n(Y)\). This identity is the reason the linear operator can act across the interface.

Denote the transformed residual of the normalized physical equation by \(R(v,e)\), with the factor \(\rho^2/s^2\) as in \eqref{eq:A1}, \emph{without} division by \(e^L\). Take as the differential contribution to \(\mathcal M\) the linearization at \(v=0,e=0\) of the transformed differential part alone, including the geometric coefficients. Include also the linear variation of the reaction coefficient on \(L\ge2\), explicitly computed below. For negative \(L\) use the undeformed \(\mathcal P\). We claim the following estimates. Write \(\|\cdot\|_+\) for the growing interior solution norm of \eqref{eq:E2}, \(\|\cdot\|_F\) for the interior source norm there, and \(\|\cdot\|_{\rm lay}\) for unweighted \(W^{2,1}_{p,\rm uloc}\) on the extension layer. For \(\|v\|_+\le b_*\) with \(b_*>0\) sufficiently small and \(\|e\|_{\rm lay}\le1\), put \(\mathcal N(v,e)=R(v,e)-\mathcal M v\). Then
\begin{equation}\label{eq:F4}
\begin{split}
 &\|\mathcal N(0,0)\|_F\le C\epsilon_s+o_s(1),\\
 &\|\mathcal N(v,e)-\mathcal N(\tilde v,\tilde e)\|_F
 \le C(b_*+o_s(1))\|v-\tilde v\|_+
                   + C\|e-\tilde e\|_{\rm lay}.
 \end{split}
\end{equation}
In these estimates \(o_s(1)\) can depend on \(A,\tau\) and the reaction on any fixed compact interval. The other constants need not.

Moreover \(\mathcal M\) satisfies the assumptions of Lemma~\ref{lem:strip} for small \(r,D,\epsilon_s\), so \eqref{eq:F2} applies to it.

\subsection{The linearized coefficients}\label{ss:coeff}

We give the verification since using the derivative of the reaction along the principal oscillation would invalidate this argument. On a unit slab at \(L=L_0\), each perturbation of the coordinates in \eqref{eq:F3} costs \(C e^{-L_0}\) times the local parabolic norm of \(v\), including its first two spatial and first time derivatives in their respective norms.

In the following identities \(D\) and \(D^2\) act in the normal plane. Let \(H\) be the total two-component displacement in \eqref{eq:F3}, \(U\) the displayed state in the new variables, \(B=(I+D_{L,Y}H)^{-1}\), \(\mathsf G=BB^\top\) and \(p_0=B^\top\nabla_{L,Y}U\). Let \(\Phi\) denote the spatial map in \eqref{eq:F3}, and \(J=B^{-1}\). The normal-plane term is exactly
\[
 -\mathsf G:D^2 U+\sum_m (p_0)_m \mathsf G:D^2H_m .
\]
Indeed differentiating \(U=u\circ\Phi\) twice in the plane produces a Hessian term \(J^\top D^2u J\) and the sum of the component Hessians times the physical gradient. The same time identity is \(U_w-p_0\cdot H_w\). For a spherical orthonormal frame geodesic at the point and a direction \(i\), the second derivative at fixed physical normal coordinates is
\[
 U_{ii}-p_0\cdot H_{ii}
  -2\,(\partial_i p_0)\cdot H_i
  + H_i^\top (D^2_{x,y}u)H_i .
\]
Here \(\partial_i p_0\) differentiates the pulled-back physical gradient at fixed new normal coordinates. This follows by differentiating the composite twice and substituting \(\partial_i p_0=(\nabla_{x,y}u_i)\circ\Phi+(D^2_{x,y}u)H_i\). Summation gives the spherical Laplacian. All top derivatives thus occur linearly. At \(v=0=e\), \(H_i=0\) and \(\partial_i p_0=0\). With subscript \(0\) denoting the base geometry, the principal and time part in the first variation is exactly
\[
 (1-\zeta+\zeta n^\top B_0 n)
 \left[-\mathsf G_0:D^2 v-c_{\Sigma,0}\Delta_\Sigma v+c_{t,0}v_w\right].
\]
The remaining contributions from \(B,\mathsf G,p_0\) use at most first derivatives of \(v\). Differentiation of \(H_0\) beyond order two is never used. All trigonometric factors have bounded fast norms.

Thus the leading coefficients are small perturbations of the undeformed ones. The lower order coefficients contain at most a single second spatial or first time derivative of the base displacement.

After multiplication of these factors by the state derivatives, costing \(O(e^{L_0})\) at the base, the linearized coefficients differ from those at zero base displacement by \(O(\epsilon_s)\) in their respective norms. The same bounds hold with the analytic coefficient sums in Section~\ref{ss:strip} by Section~\ref{ss:project}, the fast Sobolev embedding there, and the convergent rational and geometric series.

At zero base displacement the leading linearization is the undeformed operator, by the variation identity after \eqref{eq:F3}. Displacement of the point of evaluation also differentiates the undeformed residual \(\mathcal P(e^L\cos Y)\), whose scaled first spatial derivatives are \(O((h+h/\tau)e^L)\), since the two flat spatial derivatives cancel. The resulting zeroth order term is \(o_s(1)\). The slow analytic coefficient norm of \(\mathcal M-\mathcal H\) is \(O_d(r+D+\epsilon_s)\), by the explicit formulas for \(c_\Sigma,c_t\). Choose \(r,D,\epsilon_s\) sufficiently small for Lemma~\ref{lem:strip}. The implied constants and the smallness thresholds are independent of \(\tau\). The quantity \(\epsilon_s\) includes \(1/(s\tau)\), so \(s\) is chosen after \(\tau\). These computations apply with the cutoffs in \eqref{eq:F3}, including where both terms of the variation contribute.

\subsection{The remainder}

The residual at zero is covered by Section~\ref{ss:project} and \eqref{eq:D6} on \(L\ge3\) and by \eqref{eq:D2} and the cutoff bounds on smaller \(L\), where the error is \(O(\epsilon_s)\). The second order remainder of the differential part on a unit slab has difference bounded in \(L^p\) by
\[
 C e^{-L_0}(\|v\|_{\rm loc}+\|\tilde v\|_{\rm loc})
                   \|v-\tilde v\|_{\rm loc}
\]
where local norms are on slightly enlarged boxes. Each term after two variations has two factors from the variations, with at most one at top derivative order. The estimate follows by the spatial gradient embedding and the inverse matrix bounds. It also applies in the transition layer by boundedness of \(e^{L_0}\) there. This costs \(C b_*\) in \eqref{eq:F4} since \(2\alpha<1\). The extension \(e\) contributes just the undeformed differential operator on its support.

For \(L\ge2\), the reaction enters \(R\) as
\[
 -\rho_0^2 e^L b_s(L,Y)\exp(2h\zeta e^{-L}\cos Y\,v).
\]

Here \(\rho_0\) is computed with the base displacement \(H_0\). The first variation is the multiplier
\[
 -2h\rho_0^2\,\zeta\,\cos Y\, b_s(L,Y).
\]

We included it in \(\mathcal M\) because even a small multiple of the growing \(v\) need not stay bounded. Its weighted coefficient bound follows from \eqref{eq:D2}, since \(b_s\) depends only on the fast variables. The resulting remainder in the reaction term is \(O(h^2\mu_s e^{-L}|v|^2)\), with difference bounded by \(C h^2\mu_s e^{-L}(|v|+|\tilde v|)|v-\tilde v|\). For \(0\le L\le2\) the arguments of \(f\) stay in a fixed compact interval once \(A\) is chosen. Thus the reaction on that layer costs at most \(C_{A,f}s^{-2}\) in the Lipschitz estimate. This proves \eqref{eq:F4}.

For each fixed \(s\) these pullbacks have their ordinary weak derivative meaning. On compact boxes the spatial map is \(C^1\) at each time with derivative within \(C(\epsilon_s+b_*)\) of the identity, and time derivatives are in \(L^p\). One can smooth all fields, retaining the derivative bound, and use the classical formulas. Convergence of the compositions of the highest derivatives in \(L^p\) follows by first approximating a fixed \(L^p\) factor by continuous functions and using the uniform Jacobian bounds. Hence the physical field obtained by inversion is locally \(W^{2,1}_p\). The map at each sphere point is injective on the periodic strip by lifting to its convex universal cover and the gradient bound. It fixes \(L=0\), and its range includes \(0\le x\le 3N/4\) for large \(s\) since the displacement vanishes at zero and its normal derivative has norm less than \(1/8\), giving total displacement at most \(N/8\). This follows also by extending the displacement by its endpoint values and solving the inverse by a contraction on the full plane.

\section{Matching to the exterior and completing the addition}\label{sec:glue}

\subsection{The exterior Dirichlet problem}\label{ss:outside}

On \(L<0\) the correction supplies part of the exterior state. We find the rest by solving a Dirichlet problem whose solution also determines the extension \(e\) in \eqref{eq:F3}.

Here \(\|F_*\|_F\) uses the interior norm in Section~\ref{ss:strip}, with the zero extension in \(L\). Write \(\mathcal T_a=\{X:\rho<a\}\) for the tube about the chosen sphere (one component in dimension two). Our exterior is \(D(t)=\Omega\setminus\overline{\mathcal T_{a(t)}}\). All spatial cutoff operations below take place a fixed distance from the true boundary. Take \(v=\mathcal J F_*\) from \eqref{eq:F2}, with \(\|F_*\|_F\le B\), where \(B>0\) is small and fixed. Choose a smooth cutoff \(\lambda(t)\) that is one where \(m(t)\ge-D/11\) and zero where \(m(t)\le-D/10\), with derivative \(O(1/\tau)\). Take \(\chi_-(x/N)\) equal to one for \(x\ge-N/3\), zero for \(x\le-2N/3\), smooth on the line. On \(D(t)\) put
\[
 Q=\lambda(t)\chi_-(x/N)(e^x\cos y+v(x,y,\xi,w)).
\]
Extend by zero beyond the tube collar. Negative \(L\) in the inverse is exactly the physical \(x\). In particular \(Q(0)=Q(\tau)=0\) and \(\|Q\|_\infty\le C(1+B)\).

In this exterior solve
\begin{equation}\label{eq:G1}
PE=\frac{1}{A} f(A(E+Q))-P Q,\qquad
 E|_{\rho=a(t)}=G/A,\quad E|_{\partial\Omega}=0,\quad E(0)=g/A .
\end{equation}
Here \(P\) acts on the original space and time. We write \(\tilde Q,\tilde E\) for the fields associated with a second input \(\tilde F_*\). The equation is chosen so that \(A(E+Q)\) is an exact solution in the exterior, including the transition of \(Q\). Write \(\|\cdot\|_-\) for the negative strip with sup norm weighted by \(e^{-\gamma x}\), \(\gamma=1/10\). We have
\begin{equation}\label{eq:G2}
\|(\rho^2/s^2)P Q\|_-\le o_s(1)(1+B),\qquad
 \|(\rho^2/s^2)P(Q-\tilde Q)\|_-\le o_s(1)\|F_*-\tilde F_*\|_F.
\end{equation}
Indeed \eqref{eq:F2} gives \(\mathcal P v=0\) on the negative side, and \(v\) and its first spatial derivatives there are bounded by \(C B e^{x/8}\) by embedding. The bare harmonic costs \(O(h+h/\tau)e^x\) under \(\mathcal P\). Commutators with the cutoffs use only first spatial derivatives and values, with coefficients \(O(h^2/\tau+1/N)\). The same argument on the difference cancels the bare harmonic.

\subsection{A bound independent of the frequency}\label{ss:extbound}

The physical forcing in \eqref{eq:G2} carries a factor of order \(s^2\). Its concentration next to a Dirichlet boundary allows a barrier estimate without this factor.

Let \(S_0\) be supported in \(-2N/3\le x\le0\) in the exterior, with
\(\|(\rho^2/s^2)S_0\|_-\le b\). Its heat solution with zero initial and boundary data satisfies
\[
                       \|P^{-1}S_0\|_\infty\le C b
\]
for \(0<\tau\le1\) and \(s\) sufficiently large depending on \(\tau\). Indeed fix \(0<k<\gamma\). On \(-3N/4\le x\le0\),
\[
       (\rho^2/s^2)P(1-e^{kx})\ge (k^2/2)e^{kx}
\]
by \eqref{eq:A1}, since the drift tends to zero. Multiply \(e^{kx}\) by a smooth cutoff in \(x/N\) between zero and one, one on this range and zero near and below \(-N\). Extend the resulting barrier by one on the rest of the exterior. Its physical heat residual in the transition is bounded by \(C s^2 e^{-3kN/4}\) in absolute value. Thus a sufficiently large fixed multiple of \(b\) times the barrier plus \(C'b s^2 e^{-3kN/4}t\) dominates both signs by comparison. All constants are uniform once the geometry is fixed.

\subsection{The data supplied by the exterior}\label{ss:layer}

By first clipping the state argument to a fixed interval in normalized units, we can solve \eqref{eq:G1} by heat evolution and iteration for small \(\tau\). To be precise, clip \(E\) at \(\pm 2\) in the reaction and use \(|Q|\le C(1+B)\). The forcing from the clipped reaction is bounded by \(C_A\) and Lipschitz with constant \(C_A\). The linear moving Dirichlet problem can be flattened by a smooth diffeomorphism, equal to the identity off a fixed collar, transporting the initial tube boundary to the moving one. The maximum principle gives a factor \(\tau\) on bounded sources. Thus the sup norm iteration is a contraction when \(C_A\tau<1/2\). With \(g,F\) fixed and \(A\) large, \eqref{eq:G2} and comparison give
\begin{equation}\label{eq:G3}
\begin{split}
 \|E\|_\infty&\le (\|g\|_\infty+\|F\|_\infty)/A+C_A\tau+o_s(1)(1+B),\\
 \|E-\tilde E\|_\infty&\le (C_A\tau+o_s(1))\|F_*-\tilde F_*\|_F.
 \end{split}
\end{equation}
In the second bound \(C_A\) includes the uniform operator bound on \(Q-\tilde Q\). These estimates remove clipping in the prescribed order of choices. The inputs justified in Appendix~\ref{app:analysis} are the weak Dirichlet existence theorem, maximum principle, and local and boundary parabolic \(W^{2,1}_p\) estimates for smooth uniformly parabolic coefficients. For merely continuous initial data away from the tube take a uniform approximation there, use comparison and the energy estimate for differences, and retain the actual smooth local initial data at the tube. The trace compatibility at the artificial boundary is \(G(0)=g\).

For the layer \(-3\le x\le0\), \eqref{eq:G3} also holds in scaled \(W^{2,1}_{p,\rm uloc}\) with a fixed multiplicative constant on the right, and an additional \(o_s(1)\) in the first estimate. Indeed subtract \(G/A\) locally, obtaining zero boundary and initial data at the corner, and use the parabolic estimates on slightly larger boxes. The second derivatives and time derivatives of \(G/A\) in scaled variables tend to zero for fixed \(A,\tau\), as do its first derivatives. The normalized source bounds are \eqref{eq:G2} plus \(O_A(s^{-2})\), also for differences with the input norm factor.

The uniformity of the boundary estimates follows by flattening the surface in scaled boxes of fixed size. Its curvature and velocity and their fixed scaled derivatives are bounded, and one may take the flattened surface \(x=0\) in \eqref{eq:A1}. At the initial corner the subtracted function has zero initial trace and can be extended by zero to negative times in the local estimate.

For \(0\le L<1\) define the extension \(e\) used in \eqref{eq:F3} by multiplying
\[
                        3 E(-L,Y,\xi,w)-2E(-2L,Y,\xi,w)
\]
by a smooth cutoff equal to one near zero and vanishing near one. Here \(E\) is evaluated in physical scaled cylindrical coordinates. This extension matches both value and first normal derivative at zero, with the same layer estimates. In particular
\begin{equation}\label{eq:G4}
\|e\|_{\rm lay}\le C(\|g\|_\infty+\|F\|_\infty)/A+C_A\tau+o_s(1),
 \quad
 \|e-\tilde e\|_{\rm lay}\le (C_A\tau+o_s(1))\|F_*-\tilde F_*\|_F .
\end{equation}
Only the time interval between the actual endpoints is used to differentiate \(e\). The resulting \(L^p\) sources can subsequently be treated as functions on the time circle without requiring any agreement of endpoint values. A box across the time seam splits into two one-sided boxes.

\subsection{Solving the coupled equations}

Work on the closed ball of radius \(B\) in the interior source norm, with sources extended by zero outside \(0<L<N\). With \(v=\mathcal J F_*\) and \(e=e(F_*)\), recall that \(\mathcal N(v,e)=R(v,e)-\mathcal Mv\). Use the map
\begin{equation}\label{eq:G5}
                F_*\longmapsto -\mathcal N(\mathcal J F_*,e(F_*))
                        \quad\text{on }0<L<N .
\end{equation}

Here is the order of choices. Fix \(p,a_0,\beta,\eta\) as in Section~\ref{ss:fast}, with \(a_1=a_0/4\). Take \(r,D\) small enough for \eqref{eq:D6}, \eqref{eq:E3}, \(D\beta<a_0/2\) and the small geometry terms in Section~\ref{ss:coeff}. Obtain uniform bounds for the inverses and for \eqref{eq:F4} by initially imposing a sufficiently small ceiling on \(\epsilon_s\). These choices depend only on the dimension.

Take \(b_*\) small, then \(B\) small with \(C B\le b_*\), so that the contribution of \(Cb_*\) in \eqref{eq:F4} after composing with \(\mathcal J\) is below \(1/8\). Lower the ceiling on \(\epsilon_s\) to some \(\epsilon_*>0\) so that \(C\epsilon_*<B/8\) in its first line. Fix
\[
                     \kappa_d=\epsilon_* /(2D^2).
\]
For \(\Lambda(f)<\kappa_d\), \eqref{eq:D2} ensures \(\epsilon_s\le\epsilon_*\) for all sufficiently large \(s\) at every fixed \(A,\tau\).

Now take \(A\) large enough for the first term in \eqref{eq:G4}, times its constant in \eqref{eq:F4}, to be below \(B/8\). Take \(\tau\) sufficiently short and finally \(s\) large. By \eqref{eq:F2}, \eqref{eq:F4} and \eqref{eq:G4} the map has Lipschitz constant at most \(1/2\) and norm at zero less than \(B/2\). These estimates also ensure \(\|e\|_{\rm lay}\le1\). The closed ball is complete. The fixed point satisfies \(R(v,e)=0\) on the entire inner strip by \eqref{eq:F2}. The extension \(e\) is differentiated only on the actual time interval. The resulting source can be used on the time circle, splitting any box crossing the seam into two one-sided boxes.

Where \(\lambda=1\), \eqref{eq:F3} at \(L=0\) equals \(e^x\cos y+v+E\) at \(x=0\) in both value and normal derivative. The spatial coordinates are undeformed there. Thus the state across the interface has no surface measure in its time or second spatial derivatives. This follows by integration by parts on the two moving domains, or by the common traces in a flattened coordinate chart. Where \(\lambda\ne1\), the entire interface lies strictly inside \(\rho<r e^{-D/11}\). We will use no matching there.

\subsection{The physical control}\label{ss:finish}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:add} for \(d\ge2\)]
We return to the physical state \(y(t,X)\).

Use a fixed smooth spatial cutoff \(\chi_{\rm act}\) that is zero for \(\rho\le r e^{-D/16}\), one for \(\rho\ge r e^{-D/18}\) and one beyond this collar. In particular \(R_0+r e^{-D/18}<1\). On the open set \(\rho>r e^{-D/14}\), including the exterior beyond the collar, define \(y_{\rm aux}\) to be \(A(E+Q)\) in the exterior and the physical state of \eqref{eq:F3} multiplied by \(A\) on the interior. The interior is used only where \(m(t)>-D/14>-D/11\), hence \(\lambda=1\), and where \(x\le (1/8+1/14)N<3N/4\), within the range of the inverse map in Section~\ref{sec:nonlinear}. Set
\[
                  y=\chi_{\rm act} y_{\rm aux}+(1-\chi_{\rm act})g .
\]
At time zero every point where \(\chi_{\rm act}>0\) is exterior and \(Q=0,\ E=g/A\). Thus \(y(0)=g\) exactly. The same points are exterior at time \(\tau\), again with \(Q=0\). The prescribed \(F\) vanishes wherever \(\chi_{\rm act}\ne1\). The Dirichlet trace on the physical boundary is zero.

For a terminal estimate take any \(\varepsilon_0>0\), choose \(g_*\in C^2(\overline\Omega)\cap C_0(\Omega)\) equal to \(g\) near the tube with \(\|g-g_*\|_\infty<\varepsilon_0\), by cutoff and approximation. On \(D(t)\), \(P(g_*+\vartheta F)\) is uniformly bounded independently of \(\tau\) since \(F=0\) there when \(\vartheta'\ne0\). The comparison used in \eqref{eq:G3}, now subtracting this function divided by \(A\), yields
\[
 \|y(\tau)-g-F\|_\infty
 \le 2\varepsilon_0+C(A,f,g_*,F)\tau+o_s(1).
\]

The last term tends to zero by \eqref{eq:G2} and the barrier for fixed \(A,\tau\). We can first make \(\varepsilon_0\) small, next take \(\tau\) arbitrarily short and finally increase \(s\).

The residual \(P y-f(y)\) is supported in a compact subset of the original unit ball and is bounded for each fixed construction. Indeed in the transition collar put \(\chi=\chi_{\rm act}\). Since \(P y_{\rm aux}=f(y_{\rm aux})\), we have
\[
\begin{aligned}
  Py-f(y)={}&\chi f(y_{\rm aux})-(1-\chi)\Delta g-f(y)\\
             &-2\nabla\chi\cdot\nabla(y_{\rm aux}-g)-(\Delta\chi)(y_{\rm aux}-g).
\end{aligned}
\]
It suffices to bound the spatial gradient of \(y_{\rm aux}\) there. Near the initial edge subtract \(g\) in a fixed neighborhood of the transition and use the local zero-start estimate. Next to the moving surface use the matching and the layer estimate following \eqref{eq:G3} in Section~\ref{ss:layer}. In the omitted core \(g\) is \(C^2\). Elsewhere the residual is zero. The residual is therefore an admissible bounded force.

The trajectory is bounded for the entire pulse, with a bound allowed to depend on \(s\). Local regularity, the exterior Dirichlet equation and the spatial and temporal traces give the energy solution. The heat representation gives continuity into \(\mathcal C\). Taking the residual as the force proves the assertion for a single patch. The finite partition in Section~\ref{ss:swept}, with the total time and error divided among the patches, proves the proposition.
\end{proof}

\appendix

\section{Heat estimates used in the construction}\label{app:analysis}

On a smooth bounded domain the Dirichlet heat semigroup is strongly continuous on \(L^2\) and on \(\mathcal C\). Its kernel is continuous up to the sides at positive times and dominated by the free Gaussian, see \cite[Chapters 3--5]{Arendt}. We use the usual energy solution for \(L^2\) data and \(L^2\) forcing, with or without a bounded real potential. The form on \(H^1_0\) is coercive after adding \(1+\|V\|_\infty\) to the operator for a right-hand potential \(V\), so the form theorem recalled in \cite[Theorem 1.1]{Lions} applies.

For the Dirichlet eigenbasis see \cite[Theorems 1.4.8, 3.1.4 and Corollary 4.2.5]{Arendt}. The \(j\)-th coefficient against the \(L^2\)-normalized Dirichlet eigenfunction \(\phi_j\) of \(-\Delta\) with eigenvalue \(\lambda_j\) satisfies \(y_j'+\lambda_j y_j=F_j\), where \(F_j\) is the coefficient of the full right-hand side, including \(Vy\) if present. The equation integrated with factor \(e^{\lambda_j t}\) identifies every coefficient at every time. In the \(H^1_0\) inner product including the \(L^2\) term, pairing with \(\phi_j\) gives \((1+\lambda_j)y_j\). Thus the eigenfunctions are orthogonal and complete also for this inner product. Subtracting the \(L^2\) Parseval identity gives \(\sum_j\lambda_j|y_j|^2=\|\nabla y\|_2^2\). Testing by the solution gives the energy estimate, also for a bounded real potential times the state on the right, by Cauchy--Schwarz and Gronwall. Consequently bounded initial \(L^2\) norms and bounded spacetime \(L^2\) source norms give relative compactness in spacetime \(L^2\). The tail above mode \(m\) has squared integral at most \(\lambda_{m+1}^{-1}\int\|\nabla y\|_2^2\), and each fixed coefficient has an \(H^1\) time bound.

Comparison for ordered sub- and supersolutions with ordered boundary traces follows by testing their difference with its positive part. For a difference \(z\) whose boundary trace is nonpositive and whose source on \(z>0\) is at most \(Cz\), this gives
\[
 \tfrac12\|z_+(t)\|_2^2+\int_0^t\|\nabla z_+\|_2^2
 \le \tfrac12\|z_+(0)\|_2^2+C\int_0^t\|z_+\|_2^2 .
\]
For the time pairing take nonnegative time mollifiers on compact time subintervals. The mollified functions retain the side inequality, their positive parts are bounded in \(L^2_tH^1_0\) and converge strongly in \(L^2\), hence weakly in \(L^2_tH^1_0\). The mollified derivatives converge strongly in \(L^2_tH^{-1}\). The ordinary identity for the derivative of the squared positive part passes to the limit and then to the time endpoints by continuity. The spatial truncation identity follows by smooth Lipschitz approximation to the positive part with derivatives between zero and one converging to the indicator of the strictly positive half-line.

On a smooth moving domain with a smooth change to a fixed cylinder, use the same test after changing variables, rewriting the uniformly elliptic leading part in divergence form. Extra bounded first order terms are absorbed by half the coercive term and a constant times the squared positive part. The comparison constant in the conclusion is one for ordered data. Thus comparisons against explicit physical supersolutions have no loss from a possibly large coordinate velocity.

\paragraph{Local regularity.}
For \(1<p<\infty\), \(W_p^{2,1}\) denotes \(L^p\) with all spatial derivatives up to order two and the time derivative in \(L^p\).

Choose finite \(p>d+2\) (and \(p>4\) for the auxiliary two-dimensional estimates). On backward parabolic boxes of fixed size with a fixed enlargement, the local strong estimate used below is
\begin{equation}\label{eq:L1}
\|v\|_{W^{2,1}_p(Q_1)}\le C(\|\mathcal L v\|_{L^p(Q_2)}+\|v\|_{L^p(Q_2)}).
\end{equation}
Here \(\mathcal L=\partial_t-a^{ij}\partial_{ij}+b^i\partial_i+c\) has bounded coefficients, uniform positive ellipticity and a uniform spatial Lipschitz bound on \(a\). We allow a flattened side with zero values. All constants are uniform under the stated bounds. A positive bounded coefficient of \(\partial_t\) is divided out when it and the principal coefficients have the stated spatial control and it is bounded below. Only the smooth principal operators in the estimates require this argument.

To deduce this from Dong and Kim \cite[Theorems 2.3 and 2.6]{DK}, proceed as follows. Extend the matrix on a smaller patch across a flat side by reflection of its values, and blend convexly with the identity beyond the patch. Reflecting values here just extends coefficients, without reflecting a solution. Its spatial oscillation on radius \(r\) is at most \(2Cr\). Thus a uniform small radius works in the full and half-space estimates. Multiply by a cutoff with spatial derivatives of orders one and two bounded by \(C/h,C/h^2\), and time derivative by \(C/h^2\), for nested boxes with margin \(h\le 1\). A fixed large shift on the left costs a fixed multiple of \(\|v\|_p\) on the right. The extra term \(Ch^{-1}\|\nabla v\|_p\) is bounded by \(C\varepsilon\|D^2v\|_p+C_\varepsilon h^{-2}\|v\|_p\) on a slightly larger box, using the difference quotient of step \(\varepsilon h\) and the integral of the second derivative in each coordinate, directed into the domain. Choose the first coefficient below \(1/8\) and iterate over halving margins. The geometric series with ratio at most \(4/8\) gives \eqref{eq:L1}. The same argument works with \(p=2\). For a time independent flat elliptic expression, apply \eqref{eq:L1} to a time independent function. This proves the interior elliptic estimates used below.

When applying \eqref{eq:L1} to the inverses constructed by spectral expansion, first take smooth compactly supported normal data and finite smooth tangential expansions or smooth data. All such outputs are locally strong by the explicit smooth mode formulas and rapid coefficient decay. For finite lengths one can approximate in global \(L^p\) by smooth data, then by finite modes. On a fixed compact support in the normal variable this convergence controls all input box norms. Apply the local estimates to differences and pass by completeness. The same argument treats the fast elliptic kernels, first on single input blocks and then by their summable bounds.

For the embedding used here, \(p>d+2\). To see it, extend locally across a spatial flat face by \(3v(-x)-2v(-2x)\) in the normal coordinate, which matches value and first derivative. Reflect time evenly at a time end. On smaller boxes multiply by a smooth cutoff. For the resulting compactly supported field write \(v=\Gamma*(\partial_t-\Delta)v\) with the free forward Gaussian \(\Gamma\), by integration by parts for smooth fields and mollification otherwise. On a fixed bounded interval of positive kernel times both \(\Gamma,\nabla\Gamma\) are in \(L^{p'}\), \(p'=p/(p-1)\), since the spatial \(p'\)-power integral of the latter is \(C t^{-(p'+d(p'-1))/2}\). This proves uniform boundedness and continuity for the function and its gradient.

For increments with parabolic distance \(\delta=|\Delta X|+|\Delta t|^{1/2}<1\), the kernel gradient on times below \(3\delta^2\) has norm \(O(\delta^{1-(d+2)/p})\), and on longer times spatial and time differences cost the same by the derivative bounds with one extra \(t^{-1/2}\) or \(t^{-1}\). For the undifferentiated kernel time differences use the same split, giving \(O(\delta^{2-(d+2)/p})\) for pure time increments. Hence these embeddings are uniform, including on closed smaller boxes and smooth charts. The elliptic two-dimensional \(W^{2,2}\) to bounded functions estimate is the spatial Sobolev embedding.

In particular, bounded solutions of the free semilinear equation at positive times have continuous second spatial derivatives locally. To see this directly, first use a time cutoff and the bounded-domain estimate with bounded source. Then \(f(y)\) is locally parabolically Hölder by the preceding estimates. A compact interior space-time cutoff gives a free heat equation with Hölder source, including the gradient commutator. In its second spatial derivative subtract the source at the same past time and the evaluation point since each Gaussian second derivative has zero spatial integral. The absolute bound near time zero is then \(C t^{-1+\alpha/2}\) for some \(\alpha>0\). This proves continuity by truncation and dominated convergence.

Smooth moving tubes in a compact interior collar admit smooth straightening, for example by the flow of the normal radial velocity \(a'(t)\partial_\rho\) times a cutoff equal to one on the swept radii and supported inside a slightly larger collar. At fixed parameters, after this change of variables and subtraction of a smooth-enough lift, the linear Dirichlet problem for \(L^p\) sources with zero initial value is covered by the bounded-domain theorem \cite[Theorem 2.11 and Remark 2.4]{DK}. The principal matrix is smooth and uniformly positive on the compact cylinder. The straightened spatial domain has smooth disjoint boundary components. The real strong solution is the energy solution by integration by parts and energy uniqueness. A lift with two continuous spatial derivatives and one continuous time derivative suffices.

For continuous zero-boundary initial data smooth near the artificial wall, approximate uniformly by \(C^2\) data with the same local values as in Section~\ref{ss:finish}, and lift the approximating function plus the prescribed smooth increment near the wall. Comparison gives uniform convergence. The energy estimate on the straightened cylinder for differences with homogeneous sides gives energy convergence. The local bounds near the wall follow from \eqref{eq:L1} with the same lift there. For a zero initial trace after subtraction, extending the difference by zero across the initial time introduces no distributional source. The bound \eqref{eq:L1} therefore reaches the initial edge. In the scaled collar of Section~\ref{sec:glue} the uniform estimates use local charts only, not the constants of the global straightening.

\section{The spherical multiplier bound}\label{app:sphere}

We give details for the two spherical facts used in Section~\ref{ss:mult}. They ensure that the constants are uniform as the radius of the sphere increases.

On a sphere of dimension \(q\ge1\), polar separation gives eigenvalue \(j(j+q-1)\) at unit radius for the restrictions of homogeneous harmonic polynomials of degree \(j\). For homogeneous harmonic \(H_m\) of degree \(m\),
\[
 \Delta(|X|^{2i}H_m)=2i(2m+q+2i-1)|X|^{2i-2}H_m.
\]
Induction on degree, lifting each term in the decomposition of the Laplacian by this formula, shows that every homogeneous polynomial is a sum of these terms and that the Laplacian onto degree \(j-2\) is surjective. This proves the dimension formula used there. Restriction on homogeneous polynomials is injective, different eigenvalues are orthogonal by integration by parts, and restricted polynomials are dense by uniform polynomial approximation and density of continuous functions in \(L^2\). Length scaling divides frequencies by the radius. Rotations preserve each projection, so its diagonal is constant with integral equal to the multiplicity.

For the wave propagation assertion in the proof of \eqref{eq:E1}, integrate \((|v_t|^2+|\nabla v|^2)/2\) on a ball of radius \(b-t\) with \(b\) below the injectivity radius. The wave equation gives the boundary flux \(v_t\partial_\nu v\) minus this energy density, hence nonincrease. If the wave data vanish inside the initial ball, the solution vanishes in the shrinking ball by this inequality and the initial values. For a sphere the injectivity radius is its diameter, and one may take any \(b\) below the distance under test.

For smooth data this argument applies to spectral waves by approximation with partial sums. Indeed repeated spatial integration by parts gives arbitrary power decay of each degree in \(L^2\). The projector bound gives polynomial losses in sup norm, and the polynomial restriction to great circles gives polynomial loss for spatial derivatives of order one and two by the one-dimensional smooth frequency kernel. The circle kernel here also follows directly by repeated finite differences in the Fourier sum, with cost \(O(K(1+K d)^{-m})\) and a factor \(K\) for each derivative. Thus the series and the needed derivatives converge uniformly for each fixed sphere.

The kernel support statement follows by testing against pairs of smooth functions with supports at distance greater than the wave time. In the Fourier cutoff argument the small-time and tail multipliers are smooth and rapidly decreasing in the spectral variables, so the resulting localized kernels are continuous. This proves the off-diagonal bound without a dimensional constant growing with sphere radius. Intrinsic balls on the sphere have volume at most \(C_q\) times their radius to the power \(q\), by polar integration with \(\sin r\le r\).

\section*{AI assistance}
OpenAI Codex developed the mathematical argument, drafted the manuscript and checked the proof and exposition.

\end{document}